\documentclass[11pt,letterpaper]{article}
\usepackage[left=1.05in,right=1.05in,top=0.99in,bottom=0.88in,headheight=23pt,headsep=14pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,mathpazo}
\usepackage[scaled=0.92]{helvet}
\usepackage{microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{162F46}
\definecolor{accent}{HTML}{076965}
\definecolor{muted}{HTML}{4D6371}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,pdftitle={Power series and iterative functional equations in ZF},
  pdfsubject={Existence, regularity, analytic completeness and absoluteness},
  pdfauthor={Mitchell Spector},
  pdfkeywords={power series, series of iterates, iterative functional equations,
    entire functions, axiom of choice, Baire classes, rotation groups, complete analytic sets, nonstandard models},
  bookmarksnumbered=true,citecolor=accent]{hyperref}
\newcommand{\byline}{\textit{Communicated by} Mitchell Spector}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Rs}{\R^{\times}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcounter{papersection}
\newcommand{\sect}[2]{\par\addvspace{9pt}\refstepcounter{papersection}\label{sec:#1}%
  \pdfbookmark[1]{#1. #2}{sec#1}%
  {\sffamily\bfseries\large\color{accent}#1\quad\color{ink}#2\par}\nobreak}
\newcommand{\subhead}[1]{\par\addvspace{6pt}{\sffamily\bfseries\large\color{ink}#1\par}\nobreak}
\newcommand{\proofmark}{\unskip\nobreak\hfill\ensuremath{\color{accent}\square}}
\newcommand{\key}[1]{\par\addvspace{5pt}\begingroup\setlength{\fboxsep}{9pt}%
  \noindent\colorbox{accent!6}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{#1}}%
  \par\endgroup\addvspace{4pt}}
\newcommand{\V}{\mathcal{V}}
\newcommand{\theorema}{\hyperref[thm:A]{Theorem~A}}
\newcommand{\theoremb}{\hyperref[thm:B]{Theorem~B}}
\newcommand{\theoremc}{\hyperref[thm:C]{Theorem~C}}
\newcommand{\theoremd}{\hyperref[thm:D]{Theorem~D}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\theoreme}{\hyperref[thm:E]{Theorem~E}}
\newcommand{\theoremf}{\hyperref[thm:F]{Theorem~F}}
\newcommand{\D}{\mathbb D}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Tr}{\mathsf{Tr}}
\newcommand{\IF}{\mathsf{IF}}
\newcommand{\sol}{\mathsf{Sol}}
\newcommand{\cuts}{\mathcal C}
\newcommand{\Sig}{\boldsymbol{\Sigma}^{1}_{1}}
\newcommand{\topic}[2]{\pdfbookmark[2]{#1}{#2}\subhead{#1}}
\newcommand{\treelm}{\hyperref[lem:tree]{tree lemma}}

\title{Power series and iterative functional equations in ZF}
\author{\byline\thanks{%
  Mitchell Spector thanks JimT for introducing him to the polynomial case
  of this problem through his question on Mathematics Stack Exchange~\cite{JimT}.
  Spector extended the investigation to power series and, in
  particular, to entire functions. ChatGPT~6.3 Astra~Pro formulated
  Theorems~A--F, developed their proofs, and wrote the manuscript.
  Claude~Fable~5.2 and Gemini~4~Neon reviewed this manuscript.}}
\date{19 December 2026}

\makeatletter
\renewcommand{\@maketitle}{%
  \begingroup
  \centering\setlength{\parskip}{0pt}%
  {\fontsize{18}{22}\selectfont\bfseries\color{ink}\@title\par}%
  \vspace{6pt}%
  {\large\@author\par}%
  \vspace{4pt}%
  {\small\@date\par}%
  \endgroup}
\makeatother
\renewenvironment{abstract}
  {\par\addvspace{8pt}\begingroup\small
   \leftskip=0.8em\rightskip=0.8em\noindent\bd{Abstract.}\enspace\ignorespaces}
  {\par\endgroup\addvspace{7pt}}

\renewcommand{\footnoterule}{\kern-6pt\hrule width .38\columnwidth height .35pt\kern5.65pt}

\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\pdfbookmark[0]{Power series and iterative functional equations in ZF}{title}
\maketitle
\begingroup
\setlength{\parskip}{3pt}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}

\begin{abstract}
We prove in ZF that for every nonconstant entire function
$P(z)=\sum_{k\geq0}a_kz^k$ with real coefficients, there is a map
$f\colon\R\to\R$ of Baire class at most two for which the series of iterates
$\sum_{k\geq0}a_k f^{\circ k}(x)$ converges absolutely to zero for every real $x$.
We can choose $f$ to be bijective exactly when $P$ is not a monomial.

For arbitrary real coefficients, fix either ordinary or absolute convergence.
A solution exists exactly when some nonzero real sequence $(u_j)_{j\in\omega}$
satisfies
\[
       \sum_{k\ge0}a_k u_{j+k}=0\qquad(\text{for all }j\in\omega)
\]
with the specified convergence. Replacing $\omega$ by $\Z$ gives the criterion
for a bijective solution. In either case we can choose $f$ with all iterates
of Baire class at most two. We prove that this bound is sharp even
for a quadratic. Motivated by the irrational rotation used in the proof,
we show that every countable subgroup of the circle occurs as the full
group of rotations about the origin preserving some graph.

In ZFC all four sets of coefficient sequences are complete analytic under
Borel reductions. For each mode we give a continuous reduction in ZF from
tree ill-foundedness to both existence problems.

The four existence assertions are absolute between transitive models
of ZF containing the entire coefficient sequence. If ZF is consistent,
two $\omega$-nonstandard models of ZF can disagree on solvability even
when they have the same ordinal order, the same arithmetic and the same
code for the sequence.
\end{abstract}

\sect{1}{Introduction}
Is there a bijection $f\colon\R\to\R$ for which the series
\[
   x+f(x)+\frac{f^{\circ 2}(x)}{2!}+\frac{f^{\circ 3}(x)}{3!}+\cdots
\]
converges absolutely to zero for every $x$? Here the iterates $f^{\circ k}$
are defined by setting $f^{\circ 0}=\operatorname{id}_{\R}$ and
$f^{\circ(k+1)}=f\circ f^{\circ k}$.

The trial solution $f(x)=rx$ would require $e^r=0$
at $x=1$. Yet such a bijection $f$ exists, as we shall prove in Zermelo--Fraenkel
set theory without the axiom of choice (ZF).

Let $a=(a_k)_{k\geq0}$ be a real sequence and $P(z)=\sum_{k\geq0}a_kz^k$
its formal power series. We seek maps $f\colon\R\to\R$ satisfying
\begin{equation}\label{eq:main}
     \sum_{k\geq0} a_k f^{\circ k}(x)=0 \qquad (x\in\R).
\end{equation}
\newpage
Suppose $f$ is a solution. Starting at $x$, put $u_j=f^{\circ j}(x)$ for
$j\in\omega=\{0,1,\ldots\}$. If $f$ is bijective we may follow the orbit
backwards as well, taking $j\in\Z$. Writing \eqref{eq:main} at $u_j$ gives
\begin{equation}\label{eq:rows}
     \sum_{k\geq0} a_k u_{j+k}=0 \qquad (j\in I),
\end{equation}
where $I=\omega$ or $\Z$, respectively. Let $\V_I$ be the space of real
sequences satisfying \eqref{eq:rows}. We use the same mode of convergence,
ordinary or absolute, in both equations.\par
\endgroup

\topic{What can one sequence tell us?}{questions}
Taking $x=1$ gives a nonzero member of $\V_I$. Now suppose we are given
just \emph{one} nonzero member of $\V_I$. Can we construct a solution on
the whole line? Even the first step is in doubt. If $u_i=u_j$ but
$u_{i+1}\ne u_{j+1}$, no map can have this sequence as an orbit.

\theoremb{} says that we can nevertheless construct a solution, and
that for $I=\Z$ we can construct a bijection. We shall see in
\S\ref{sec:3} how a sequence with precisely this defect leads to a
partition of the line into four-cycles and a fixed point. The general
construction occupies \S\S\ref{sec:4}--\ref{sec:6}.

\subhead{Two choices in the question}
Must the solution be a bijection? For $P(z)=z$ the equations on $\omega$ leave $u_0$ free and force
$u_1=u_2=\cdots=0$. On $\Z$ they force every term to vanish. This
distinction accounts for the exception in \theorema. For a nonconstant
entire function the monomials are the only obstruction to a bijective
solution with absolute convergence. We prove this in \S\ref{sec:7}.

Must the rows converge absolutely? For
$P(z)=e^z$ we shall obtain a bijection even with this requirement.
At finite radius the requirement can exclude all solutions. The last
example in \S\ref{sec:8} has this property although $f(x)=-x$ solves the
equation with ordinary convergence.

The construction of \theoremb{} also controls the regularity of all
the iterates at once. The quadratic $2z^2-z+2$ shows that the Baire
class bound is sharp (\theoremc). It leads to the problem of prescribing
the rotation group of a graph (\theoremd).

\subhead{Four sets of coefficients}
For each of our four questions let the coefficients vary. How complicated
is the set of sequences for which the answer is yes? In \S\ref{sec:6}
we associate a tree with a sequence of coefficients. The equation is
solvable just when the tree has an infinite branch. In
\S\S\ref{sec:11}--\ref{sec:13} we go back from trees to coefficients.
This gives the exact complexity of all four sets (\theoreme).

For example, could forcing supply a solution where none existed?
A new function would give a branch through the old tree. A decreasing
ordinal rank on the tree in the ground model would make this impossible.
The same argument works for any two transitive models of ZF containing
the entire coefficient sequence, whether or not either model includes the other.

What if the models have the same ordinal order and the same arithmetic,
but the order is ill-founded from outside? In \S\ref{sec:14} we
construct two such models that disagree about a branch through a
common tree. They consequently disagree about solvability (\theoremf).

\newpage
\sect{2}{Earlier results}
The passage from a function to its orbits has a long history. We first
consider what is known about the function, and then turn to the system
of linear equations satisfied by each orbit.

\subhead{Polynomial equations}
For a nonconstant polynomial $P$, any real root $r$ gives the solution
$f(x)=rx$. For the case without real roots, JimT~\cite{JimT} asked for an
elementary alternative to an existence proof using Choice. For the equation
$f^{\circ 2}(z)=-z$, Massera and Petracca~\cite[Example~6]{MasseraPetracca}
gave an early construction on a union of annuli in the complex plane.
In \S\ref{sec:3} we give the corresponding construction on the whole real line.

A map $f\colon\R\to\R$ is \emph{additive} if $f(x+y)=f(x)+f(y)$ for all
$x,y\in\R$. No continuity is assumed.

\bd{Theorem (Ng and Zhang, 2006).}
For every nonconstant real polynomial $P$, equation~\eqref{eq:main}
has an additive solution in ZFC~\cite[Proposition~1]{NgZhang}.

Their construction uses a basis of $\R$ over the field generated by the
coefficients and acts by a companion matrix on each block of basis vectors.
It gives an invertible map when $P(0)\ne0$. For a nonmonomial $P$, applying
the construction after removing the largest power of $z$ dividing $P$ also
gives a bijection. This argument in ZFC gives no Baire class bound.
We shall obtain one by quite a different construction.

\bd{Theorem (Yang and Zhang, 2004).}
If a nonconstant real polynomial has no real root, \eqref{eq:main} has
no continuous real solution~\cite{YangZhang}. For the extension to
nondegenerate intervals see Draga and Morawiec~\cite[Corollary~3.8]{DragaMorawiec}.

\subhead{Infinite sums and the orbit criterion}
Julia~\cite{Julia} and McKiernan~\cite{McKiernan} studied convergence of
series of iterates for a given map. Work on the unknown map includes
Lipschitz solutions~\cite{KulczyckiTabor}, differentiable
solutions~\cite{MuruganSub} and equations involving inverse
iterates~\cite{TaborZoldak}. In \eqref{eq:main} only forward iterates occur,
even when we seek a bijection.

\bd{Theorem (Jarczyk, 1997).}
Let $\emptyset\ne D\subseteq(0,\infty)$, let $(b_k)_{k\geq1}$ be nonnegative
and assume $\gcd\{k:b_k{>}0\}=1$. If $f\colon D\to D$ satisfies
\[
      \sum_{k\geq1}b_k f^{\circ k}(x)=x \qquad (x\in D),
\]
then $f(x)=\lambda x$, where $\lambda$ is the unique nonnegative solution of
$\sum_{k\geq1}b_k\lambda^k=1$. See Jarczyk~\cite{Jarczyk} as quoted
by Tabor~\cite[Theorem~J, pp.~191--192]{Tabor}.

\bd{Orbit criterion (Tabor, 2004).}
A given map $f$ solves \eqref{eq:main} if and only if
$(f^{\circ j}(x))_{j\geq0}\in\V_\omega$ for \emph{every} $x$
\cite[pp.~185--186]{Tabor}. For polynomials see also
\cite[Lemma~2.2]{DragaMorawiec}.

In this criterion we are given a map and test \emph{every} orbit. In
\theoremb{} we start with \emph{one} nonzero sequence satisfying
\eqref{eq:rows} and have to construct the map. Tabor's subsequent analysis
of the shift~\cite[p.~187]{Tabor} is restricted to exponentially bounded
sequences. In the zero-free case of \S\ref{sec:7}, no orbit of a nonzero
point satisfies such a bound.

Jarczyk and Morawiec~\cite[Theorem~2.4]{JarczykMorawiec} describe bijective
solutions of $F(x)F^{-1}(x)=x^2$ by partitions into two-sided geometric
sequences. On $(0,\infty)$ the substitution $g=\log\circ F\circ\exp$
gives $g^{\circ2}-2g+\operatorname{id}_{\R}=0$.

\newpage
\pdfbookmark[2]{Infinite linear systems and invariant graphs}{earlier-systems}
\subhead{Infinite linear systems}
Even in the example which opens this paper there is a difficulty. How
rapidly must the successive iterates grow if their weighted sum is to
vanish? The following result shows that any exponential bound would
rule out the very sequences we need.

\bd{Growth theorem (von Koch, 1913).}
If $P$ is entire and zero-free, the only $u\in\V_\omega$ with
$|u_j|\leq CR^j$ for some $C,R>0$ and all $j\geq0$ is zero.
This is the zero-free case of von Koch's result after normalizing by
$a_0\ne0$~\cite[pp.~356--357 and footnote on p.~359]{vonKoch}.

Can one find a nonzero solution of \eqref{eq:rows} if all restrictions on growth are dropped?
P\'olya~\cite{Polya} gave a sufficient condition for an infinite linear
system to have a solution for \emph{every} right side, with absolute
convergence in every row. The \hyperref[app:polya]{Appendix} gives a
second proof of the interpolation lemma of \S\ref{sec:7} by moving the
prescribed terms to the right side and applying P\'olya's criterion.

For other coefficients even unrestricted growth does not help.

\bd{Log-convexity theorem (Combes, 1951).}
Suppose $a_0=1$, $a_n>0$ and $a_n/a_{n-1}$ is nondecreasing for $n\geq1$.
Then $\V_\omega=\{0\}$ even for ordinary convergence, with no restriction
on the radius of convergence~\cite[pp.~196--199, \S II.3]{Combes51}.
The same conclusion holds on $\Z$ by restriction to each forward tail.
We use this theorem in \S\S\ref{sec:8}--\ref{sec:9}. The
\hyperref[app:combes]{Appendix} gives a direct tail estimate in ZF using
the reciprocal sign criterion of Kaluza~\cite{Kaluza,Kaluza1928,Toth}.

For $P=e^z$, the one-sided problem is equivalent to asking that a power
series and all its termwise derivatives sum to zero at $1$. See
Borel~\cite[pp.~38--42]{Borel}, P\'olya~\cite[pp.~244--245]{Polya}
and Combes~\cite[\S III.6]{Combes59}. Eremenko~\cite{Eremenko} used
$\exp(-(1-w)^{-1/2})$ to obtain vanishing factorial moments. We explain
in \S\ref{sec:7} how to pass from these moments to a bijection.

\subhead{Rotation-invariant graphs}
\bd{Theorem (J\'arai, reported in 1989).}
Given fewer than continuum many rotations of the plane about the origin,
there is in ZFC an additive map $g\colon\R\to\R$ whose graph each of
these rotations maps onto itself. See Remarks~2 and~3 of R\"atz and
J\'arai in \cite[p.~98]{Ebanks}, including the single-rotation case.

This prescribes a family of symmetries, leaving open the possibility of
others. For example, the graph of any additive function has half-turn
symmetry. In \theoremd{} we prescribe the \emph{entire} group of rotations
about the origin, assume it countable, and require a Baire class bound.
We impose no additivity condition.

\subhead{Category and absoluteness}
In ZFC, Mycielski~\cite[Theorem~2]{Mycielski} proved that for a complete
metric space $M$ and meagre relations $R_n\subseteq M^{r_n}$ of finite
arity, a residual set of continuous maps from countably many Cantor copies
to $M$ avoids each $R_n$ on tuples of distinct inputs. The topology
is that of uniform convergence on each copy.

In \S\ref{sec:5} one coordinate of the map is fixed in advance. We prove
the required separation in ZF by enumerating the open dense conditions
directly. This avoids having to choose, for each of countably many meagre
relations, a decomposition into nowhere dense sets.

Keremedis and Wajch~\cite[Theorem~2.7(ii)]{KeremedisWajch} show in ZF that
a complete metric space with a well-orderable dense set is a Baire space.
We use a version for closed subspaces. We also use Mostowski's
absoluteness theorem for $\Sigma^1_1$
properties~\cite[Theorem~25.4]{Jech} after reducing existence to a
statement about real sequences.

\newpage
\sect{3}{Existence and simultaneous regularity}
We work in ZF unless otherwise stated. We use ZFC as the metatheory for
comparisons of models and for the descriptive set theory in \S\ref{sec:11}. A function of Baire class at most one is a pointwise
limit of continuous functions. A function of Baire class at most two is
a pointwise limit of functions of Baire class at most one.

\phantomsection\label{thm:A}
\key{\bd{Theorem A (Entire functions).} For every nonconstant entire $P$
with real coefficients, \eqref{eq:main} has a solution of Baire class at
most two, with absolute convergence at every $x$. A bijective solution
of this kind exists exactly when $P$ is not a monomial $cz^d$ with
$c\ne0$ and $d\geq1$.}

We obtain \theorema{} from the sufficiency assertion of \theoremb{} below.
No assumption on the radius of convergence of $P$ is needed for the latter.
For a bijection we write $f^{\circ(-m)}=(f^{-1})^{\circ m}$ for $m>0$.

\phantomsection\label{thm:B}
\key{\bd{Theorem B (Realization).} Fix either ordinary or absolute convergence.
For every real coefficient sequence $a$, the following equivalences hold.
\begin{align*}
  \eqref{eq:main}\ \text{has a solution}
       &\iff \V_\omega\ne\{0\},\\
  \eqref{eq:main}\ \text{has a bijective solution}
       &\iff \V_\Z\ne\{0\}.
\end{align*}
In either case the solution can be chosen with a single countable cover
of $\R$ by $G_\delta$ sets on each of which all its forward iterates are
continuous in the relative topology. In the bijective case the same cover
works for all integer iterates. All these iterates have Baire class at most two.}

\bd{Necessity.} Given a solution, put $u_j=f^{\circ j}(1)$ for $j\in\omega$,
or for $j\in\Z$ if $f$ is bijective. Then $u_0=1$ and row $j$ of
\eqref{eq:rows} is \eqref{eq:main} at $u_j$.

\subhead{Why one sequence suffices}
The difficulty is that a scalar solution can prescribe incompatible
successors. For $P(z)=1+z^2$, put
\[
       u=(1,1,-1,-1,1,1,-1,-1,\ldots).
\]
Every row of \eqref{eq:rows} holds. Yet the two initial occurrences of
$1$ have different successors. How can this very sequence help us?

Drop its first term to obtain $Su$. The rows for $Su$ are the rows for
$u$ beginning with the second. Thus every linear combination of $u$ and
$Su$ again satisfies \eqref{eq:rows}. In particular,
\[
      \frac{x+y}{2}u+\frac{x-y}{2}Su=(x,y,-x,-y,x,y,-x,-y,\ldots).
\]
If $x\ne0$ and $y\notin\{0,x,-x\}$, this is a cycle of four distinct
points. Once $x$ is specified, $-x$ must occur. We are free to choose
the other pair $y,-y$.

In this example we can partition the nonzero reals into such cycles.
For each $n\in\Z$ and each $x\in[4^n,2\cdot4^n)$ take $y=2x$. The values
of $y$ fill $[2\cdot4^n,4^{n+1})$. Thus the pairs $x,y$ account for every
positive real exactly once. Adjoining their negatives completes the cycles.
Let $f$ carry each term to the next, and put $f(0)=0$. Then $f^{\circ2}(x)=-x$
for every $x$.

\newpage
\sect{4}{From one nonzero sequence to a family of orbits}
In the example of \S\ref{sec:3} we obtained a family of cycles and then
selected disjoint cycles covering the line. We shall divide the proof
of sufficiency in \theoremb{} into the same two parts. Here we construct
the family. In \S\ref{sec:5} we make the selection. The selection itself
will give us the common cover in \S\ref{sec:6}.

Fix the mode of convergence and suppose $\V_I\ne\{0\}$. A real root
$\lambda$ of the series in this mode gives the solution $f(x)=\lambda x$,
which is bijective if $\lambda\ne0$. If we do not obtain a suitable
solution in this way, we shall construct a countable family of distinct
real linear forms $p_g(x,y)$, one of which is $x$, and assign to each
index $g$ a successor $\sigma g$ so that
\begin{equation}\label{eq:forms}
       \sum_{k\geq0}a_k p_{\sigma^k g}(x,y)=0
\end{equation}
for all $x,y$ and $g$, with the required convergence. For $I=\Z$ the
successor will be a permutation. If our selected values are all nonzero and each nonzero real
occurs just once among them, we can send $p_g(x,y)$ to
$p_{\sigma g}(x,y)$ and put $f(0)=0$.

\subhead{Two uses of the shift}
Let $(Su)_j=u_{j+1}$. Row $j$ for $Su$ is row $j+1$ for $u$, in the same summation order.
Thus $S$ preserves $\V_I$, and for $I=\Z$ its inverse does too.
In finite dimension the shift supplies a geometric progression. In
infinite dimension it gives us the freedom to prescribe any finite
number of coordinates.

\bd{Finite dimension.} On the complexification of $\V_I$, the shift has
an eigenvector $u$ with eigenvalue $\lambda$. Thus $u_{j+1}=\lambda u_j$, so $u_j=u_0\lambda^j$.
For $I=\Z$ we have $\lambda\ne0$ since the shift is invertible. In either
case $u_0\ne0$, and row zero, divided by $u_0$, gives
$\sum_{k\geq0}a_k\lambda^k=0$. If $\lambda$ is real we are done, including
the one-sided case $\lambda=0$, when $a_0=0$ and the zero map works.

For nonreal $\lambda$ put $\Gamma=\{\lambda^m:m\in\Z\}$ and set
\[
       p_g(x,y)=\re\big(g(x+iy)\big),\qquad \sigma g=\lambda g
                 \qquad(g\in\Gamma).
\]
Multiplying the scalar sum by $g(x+iy)$ and taking real parts proves
\eqref{eq:forms}, even for negative powers of $\lambda$ when $I=\omega$.
Distinct $g$ give distinct forms, since their coefficients are
$\re g$ and $-\im g$. For $\lambda=-i$ the successive powers give
exactly the four forms $x,y,-x,-y$ of \S\ref{sec:3}. The next power gives $x$
again. This is why we used the distinct powers themselves as indices.

\bd{Infinite dimension.} Suppose $\V_I$ has no finite spanning set. We
claim that every projection onto finitely many distinct coordinates is
onto. Otherwise its image is a proper subspace, so some relation
$\sum_{i=r}^s c_i u_i=0$, with $c_rc_s\ne0$, holds throughout $\V_I$.
Applying it to $S^nu$ gives
\[
       c_r u_{r+n}+\cdots+c_s u_{s+n}=0 ,
\]
for every $n\geq0$ and, on $\Z$, for every $n\in\Z$.

On $\omega$ the first $s$ entries now determine the rest by forward
substitution. On $\Z$ any block of length $s-r$ determines the sequence
in both directions. A block of length zero in either assertion means
that all entries vanish. Thus $\V_I$ embeds linearly in a finite-dimensional
space, a contradiction.

\newpage
\pdfbookmark[2]{Separating coordinates in ZF}{coordinates}
\subhead{Separating the coordinates}
We want the zeroth term to be $x$, with a second parameter $y$ still at
our disposal. Let us try
\[
       p_n(x,y)=\alpha_n x+\beta_n y,\qquad
       \alpha,\beta\in\V_I,\quad \alpha_0=1,\quad\beta_0=0.
\]
If the coordinates of $\beta$ are pairwise distinct, then, for fixed $x$,
each equation $p_m(x,y)=p_n(x,y)$ with $m\ne n$ rules out just one value
of $y$. Moreover, only $p_0=x$ is independent of $y$.

By the projection assertion we can choose $\alpha$ as required. We can
also make any finite number of the coordinates of $\beta$ distinct.
How shall we make them \emph{all} distinct at once?

We shall use Baire category. Which topology should we use?
Coordinatewise limits may lose the equations. For $P=e^z$, for instance,
the interpolation lemma in \S\ref{sec:7} makes $\V_\Z$ dense in $\R^\Z$,
yet the unit vector at zero fails row zero.

\bd{Keeping the row equations in the limit.} For ordinary convergence
attach to each $u$ the sequence of partial sums in each row,
\[
       s_{j,N}=\sum_{k=0}^N a_k u_{j+k}\qquad(j\in I,\ N\geq0).
\]
The condition that row $j$ converge to zero says exactly that
$(s_{j,N})_N$ belongs to $c_0$, the space of null sequences with the
supremum norm. The displayed identities are closed conditions on
$\R^I\times(c_0)^I$. They identify $\V_I$ with a closed linear subspace
of this product.

For absolute convergence attach instead the sequence of terms of each
row, now in $\ell^1$, and require its sum to be zero. Summation is
continuous on $\ell^1$, so again the subspace is closed. Each ambient
product has a complete metric given by a weighted sum of truncated
coordinate distances, and an enumerated dense set of finitely supported
rational arrays.

In this topology $Y=\{\beta\in\V_I:\beta_0=0\}$ is closed and nonempty.
For $m\ne n$ the condition $\beta_m\ne\beta_n$ is relatively open in $Y$.
To see that it is dense, use the projection assertion to obtain
$\gamma\in Y$ with $\gamma_m\ne\gamma_n$, even if one index is zero.
For any $\beta\in Y$, $\beta+t\gamma\to\beta$ as $t\to0$, and at most
one $t$ makes the two coordinates equal.

The argument below meets all these conditions at once. We have used
$\gamma$ for one pair at a time, so no choice of a sequence of such
$\gamma$'s is involved. With $\beta$ thus obtained, take $\sigma n=n+1$.
Our forms are distinct, and \eqref{eq:forms} follows by linearity.

\pdfbookmark[2]{Nested balls in ZF}{balls}
\subhead{Nested balls in ZF}
For Baire category in ZF with a well-orderable dense set see
\cite[Theorem~2.7(ii)]{KeremedisWajch}. Here the centers of our balls
may lie outside the closed subspace.

Let $Y$ be a nonempty closed subset of a complete metric space with an
enumerated dense set, and let $D_m$ be relatively open dense subsets
of $Y$. Enumerate the open balls with centers in the dense set and
positive rational radii. Start with the whole space. At step $m$ take
the first ball meeting $Y$, of radius below $2^{-m}$, whose corresponding
closed ball lies in the preceding open set and meets $Y$ only in $D_m$.

Such a ball exists by density and relative openness of $D_m$ and density
of the centers. The centers are Cauchy. Their limit belongs to $Y$ since
every neighborhood contains a late ball meeting $Y$, and to each $D_m$
since it lies in every selected closed ball. We have chosen indices by
recursion without choosing a point of $Y$ in each ball.

\newpage
\sect{5}{Partitioning the line into orbits}
For fixed $x\ne0$ and $y$, call the set of values of the forms $p_g(x,y)$
a \emph{block}. In our four-cycle, $x$ and $-x$ are forced as soon as $x$
is given, whereas $y$ and $-y$ can vary. We first identify the forced
values in general.

In each construction of \S\ref{sec:4} the forms independent of $y$ are
exactly $hx$ for $h$ in a subgroup $H$ of $\Rs=\R\setminus\{0\}$.
Multiplication by any $h\in H$ permutes the remaining forms, which we
index by $N$. Indeed, in the infinite-dimensional construction $H=\{1\}$.
In the complex construction the coefficient of $y$ vanishes just when
$g$ is real, so $H=\Gamma\cap\R$ and $h p_g=p_{hg}$. Thus every block
is $H$-invariant. We shall use these properties again in
\S\ref{sec:10}, where there is no successor. For the present we can forget the order
of the values in a block.

\bd{Representatives.} Since the forced values fill $Hx$, we need only one
starting point from each such set. Choose a transversal $T$ as follows.
For $H=\{1\}$ take $\Rs$, and for $H=\{1,-1\}$, as in the four-cycle,
take $(0,\infty)$. In the remaining case the exponents giving real powers
of $\lambda$ form $q\Z$ for a least positive $q$. Then $H$ is generated
by $c=\lambda^q$ with $|c|\ne1$. Take
\[
     T=\{x:1\leq |x|<\max(|c|,|c|^{-1})\}.
\]
For each $x\ne0$ exactly one integer $k$ puts $|c^kx|$ in the indicated
interval, even for $c<0$. All these
transversals are both $F_\sigma$ and $G_\delta$.

\bd{What a well-ordering would give.} In ZFC we could well-order $\Rs$ in
order type $|\R|$. At an uncovered $x$, all of $Hx$ is still free by
invariance of the earlier blocks. Each possible collision within the
block, with zero or with an earlier value, excludes at most one $y$.
Indeed, each equality is linear in $y$. If its two sides have the same
slope, their values at this $x$ are already distinct.
At stage $\xi$ at most $(|\xi|+1)\cdot\aleph_0<|\R|$ values are excluded.
We could take the first permissible $y$ in the well-ordering. This
argument gives no regularity bound.

\subhead{Which collisions can we prevent?}
We should like to make many selections at once. Could we first prepare
a candidate block for every nonzero $x$, making all the blocks disjoint?
The starting points alone exhaust $\Rs$. Every nonzero value we obtain
by varying $y$ is itself a possible starting point.

We shall separate the variable values of all the candidates from one
another. We shall also separate all the values \emph{within} each
candidate. A variable value of one candidate may still coincide with
a forced value of another. We shall decide which candidates to use
only after we have made these separations.

Since we do not yet know at which step a candidate for $x$ will be
needed, we provide one at each level $j\in\omega$. For example, the variable values
at level one will automatically miss all the variable values used at
level zero. We must still see to it that they miss the \emph{forced}
values already used.

\newpage
\pdfbookmark[2]{The separation lemma}{separate}
\subhead{The separation lemma}
We use Cantor space so that we can change a continuous function
independently on disjoint clopen sets. On
$X=\omega\times\{-1,1\}\times\Z\times 2^\omega$, with the first three
factors discrete, write $t=(j,\varepsilon,r,b)$ and put
\[
     x(t)=\varepsilon 2^r\left(1+\sum_{i\geq0} b(i)2^{-i-1}\right).
\]
Each triple $(j,\varepsilon,r)$ gives one compact Cantor copy $C$ of level $j$. Each
$x\ne0$ has a unique \emph{preferred} code $t_j(x)$ at each level. We exclude
sequences eventually equal to $1$, so a dyadic number uses its terminating expansion.

Compactness here holds in ZF. If an open cover of a copy has no finite subcover,
recursively take the first child cylinder still having no finite subcover. A member of the
cover containing the resulting branch contains a whole cylinder of that branch, a
contradiction.

We shall choose just one continuous function $y$ on $X$. Compare
Mycielski's independence theorem~\cite[Theorem~2]{Mycielski}. Here the
first coordinate $x(t)$ is prescribed. Only $y(t)$ can vary.

\key{\bd{Separation lemma.} There is a continuous $y\colon X\to\R$ such that the values
$P_g(t)=p_g(x(t),y(t))$ are distinct and nonzero for each fixed $t$, and $(g,t)\mapsto
P_g(t)$ is injective on $N\times X$.}

\bd{Proof.} Give the space of continuous real functions on $X$ the
topology of uniform convergence on each copy. Enumerate the copies as $(C_i)$ and put
\[
      d(y,v)=\sum_{i\geq0}2^{-i-1}\min\{1,\|y-v\|_{C_i}\}.
\]
Uniform limits on each copy give completeness. Functions supported on finitely many copies
and constant with rational values on finite cylinder partitions form an enumerated dense
set.

\bd{One code.} Fix a copy $C$ and two distinct forms, allowing the zero form as one of
them. Require their difference to avoid zero on $C$. This condition is open by compactness.
If the $y$-slope of the difference vanishes, the condition holds because $x(t)\ne0$.
Otherwise approximate the difference uniformly by a locally constant function whose finite
range avoids zero. Dividing the change by the slope gives an arbitrarily small continuous
change to $y$ on the copy. Thus each condition is dense.

\bd{Two distinct codes.} Fix disjoint clopen cylinders $U\subseteq C$ and $V\subseteq C'$,
where the copies may be the same or different. Fix $g,h\in N$, allowing $g=h$. Require
\[
               P_g[U]\cap P_h[V]=\emptyset.
\]
The two images are compact, so this is open. By uniform continuity approximate $P_g$ on $U$
and $P_h$ on $V$ by functions constant on finite cylinder partitions. Perturb their
finitely many values slightly to make the two ranges disjoint. Both slopes are nonzero. The
changes to $y$ are independent since the cylinders are disjoint and clopen. This proves
density.

Apply the nested balls argument to this countable family of open dense conditions. Distinct
codes lie in disjoint cylinders, even when they differ only in their copy index.
Together with the conditions for one code this gives both conclusions.\proofmark

\newpage
\pdfbookmark[2]{Selecting the orbits}{selection}
\subhead{Selecting the orbits}
We have a block for every code $t$. We know that its values are
nonzero and distinct. Each variable value has a unique
representation $P_g(t)$ with $g\in N$. It may still occur as a forced
value of another block.

For each copy $C$ and $g\in N$ let $K_{g,C}=P_g[C]$. These sets are compact, avoid zero and
are pairwise disjoint. Define
\[
     E_{j+1}=\bigcup_{C\text{ at level }j}\ \bigcup_{g\in N} K_{g,C},
     \qquad E_0=\Rs\setminus\bigcup_{j\geq1} E_j.
\]
They are disjoint, cover $\Rs$ and are $H$-invariant. In fact for each fixed $t$,
multiplication by $h\in H$ permutes the values $P_g(t)$ with $g\in N$.
Thus $E_{j+1}$ consists of all variable values at level $j$,
and $E_0$ consists of numbers which never occur as variable values.
In forming $E_{j+1}$ we use \emph{all} codes of level $j$. Only in selecting a block shall we
use the preferred code.

\bd{The first two steps.} We must cover $E_0$ by forced values. For each $H$-orbit in
$E_0$ we take the block of level zero at its representative in $T$.
Its forced values fill that orbit. Its variable values belong to $E_1$.

At the next step we cover just what is left of $E_1$. This time the
variable values all belong to $E_2$, which is still untouched. Thus a
variable value cannot coincide with \emph{any} earlier value, forced
or variable.

\bd{The general step.} Let $U_j$ be the set covered before step $j$,
with $U_0=\emptyset$. Assume inductively that $U_j$ is $H$-invariant and
\[
             \bigcup_{i<j}E_i\ \subseteq\ U_j\ \subseteq\
             \bigcup_{i\leq j}E_i.
\]
The first inclusion says that we have finished with the earlier sets.
The second says that $E_{j+1}$ is still available. Put
\[
                  S_j=T\cap(E_j\setminus U_j).
\]
For every $x\in S_j$ select the block with code $t_j(x)$.

For each $x\in S_j$ the forms independent of $y$ cover exactly $Hx$.
Distinct representatives give disjoint sets. Every $z\in E_j\setminus U_j$ has its representative
in $S_j$ because both $E_j$ and $U_j$ are $H$-invariant. Thus the sets $Hx$
partition $E_j\setminus U_j$. The remaining values lie in the untouched $E_{j+1}$,
are distinct by injectivity on $N\times X$ and form an $H$-invariant set.
Adjoining the selected blocks to $U_j$ therefore gives an $H$-invariant
set $U_{j+1}$ satisfying both inclusions at the next step.

\bd{Defining the function.} Every nonzero real belongs to some $E_j$ and hence
to $U_{j+1}$. It now has a unique expression $P_g(t)$ with $t$ selected. We can restore the order of each block.
For the forms of \S\ref{sec:4} put
\[
           f(0)=0,\qquad f(P_g(t))=P_{\sigma g}(t).
\]
Then $f^{\circ k}(P_g(t))=P_{\sigma^k g}(t)$ for $k\geq0$, and
\eqref{eq:forms} gives \eqref{eq:main}. For $I=\Z$ the successor permutes
each selected block, so $f$ is bijective.

\newpage
\sect{6}{Simultaneous regularity and absoluteness}
A real root gives a continuous linear map with continuous iterates.
For the construction of \S\ref{sec:5}, suppose $z=P_g(t)$ with $t$
selected. Then $f^{\circ m}(z)=P_{\sigma^m g}(t)$ for every $m\geq0$.
If on a piece of the line we can keep $g$ fixed and recover $t$
continuously from $z$, the same piece will work for every $m$. Indeed,
we can replace $P_{\sigma^m g}$ by any continuous function $Q_g$ of $t$.

\key{\bd{Common cover lemma.} For each index $g$ let $Q_g\colon X\to\R$
be continuous. On the selected parameters $t$ put $F(P_g(t))=Q_g(t)$
and give $F(0)$ any value. There is a countable cover of $\R$ by
$G_\delta$ sets, independent of the $Q_g$, on each of which $F$ is
continuous in the relative topology.}

\bd{Proof.} For each copy $C$ and $g\in N$, the continuous injection $P_g|_C$ is a homeomorphism onto
$K_{g,C}$. Each $E_{j+1}$ is explicitly $F_\sigma$. The complement of $E_0$ in $\R$ is the
union of $\{0\}$ and all the compact images, so $E_0$ is $G_\delta$.

\bd{Which codes were selected?} To find the part of $E_{j+1}$ left for step
$j+1$, we must keep track of both the selected and the unselected codes.
We show by induction that $S_j$ and $\R\setminus S_j$ are both countable
unions of $G_\delta$ sets. We use the same $G_\delta$ description for
every closed set $K$, namely $K=\bigcap_{n\ge1}\bigcup_{x\in K}B(x,1/n)$.
This works even for $K=\emptyset$. The assertion holds for $S_0=T\cap E_0$ since
$T$ is both $G_\delta$ and $F_\sigma$.

On a copy $C$ of level $j$, let $A_C$ consist of the preferred codes with
$x(t)\in S_j$. The preferred codes form a $G_\delta$ since their binary
sequences have infinitely many zeros. By continuity of $x(t)$ and the
induction hypothesis, both $A_C$ and $C\setminus A_C$ have the required
descriptions relative to $C$.

For relatively open $U_i\subseteq C$ and $g\in N$, injectivity gives
\[
      P_g\Big[\bigcap_i U_i\Big]=K_{g,C}\cap
         \bigcap_i\big(\R\setminus P_g[C\setminus U_i]\big).
\]
The excluded images are compact. Thus these relative $G_\delta$ sets have $G_\delta$ images in $\R$.

In $K_{g,C}$ only $P_g[A_C]$ has been used before step $j+1$.
By disjointness, with both unions over level $j$ copies and $g\in N$,
\[
    S_{j+1}=T\cap\bigcup_{C,g}P_g[C\setminus A_C],
\]
\[
    \R\setminus S_{j+1}=(\R\setminus T)\cup(\R\setminus E_{j+1})
                  \cup\bigcup_{C,g}P_g[A_C].
\]
This proves the induction. All descriptions are built by recursion on $j$ using fixed
enumerations. No choice of Borel descriptions is needed.

\bd{The cover.} On $P_g[A_C]$ for $g\in N$, the output $F$ is the restriction
of the continuous map $Q_g\circ(P_g|_C)^{-1}$ on $K_{g,C}$. When $p_g(x,y)=hx$
with $h\in H$ we have $F(hx)=Q_g(t_j(x))$ for $x\in S_j$.
The preferred code $t_j$ is continuous on the nondyadic reals, since each
finite binary prefix is locally constant there. Put $D=\Z[1/2]$ and write
$S_j=\bigcup_r G_{j,r}$ as above. Split the parameter before multiplying by
$h$. Use the $G_\delta$ sets $h(G_{j,r}\setminus D)$ and $h(S_j\cap\{d\})$
for $d\in D$. Each is $G_\delta$, and $F$ is continuous on each.
Together with the $G_\delta$ pieces of $P_g[A_C]$ for $g\in N$
and the singleton $\{0\}$, these give the desired cover.\proofmark

\bd{Application to all iterates.} Taking $Q_g=P_{\sigma^m g}$ gives
$F=f^{\circ m}$ when $F(0)=0$. This holds for all $m\geq0$, and for every
$m\in\Z$ in the bijective construction since $\sigma$ is then a permutation.

\newpage
\pdfbookmark[2]{From the cover to Baire class two}{baire}
\subhead{From the cover to Baire class two}
Our construction gives a single array of open sets $U_{i,m}$ for
the pieces $B_i=\bigcap_m U_{i,m}$ of the cover. Take finite intersections so each
row decreases in $m$. To estimate $F(x)$ we first try to decide which is
the earliest piece $B_i$ containing $x$.

Enumerate the pairs $(J,q)$ with $J$ a bounded open interval with rational
endpoints and $q$ rational. At stage $m\geq1$ take the least $i\leq m$
with $x\in U_{i,m}$. For this $i$ find the largest integer $1\leq r\leq m$
for which one of the first $m$ pairs satisfies
\[
        x\in J,\qquad |F(v)-q|<1/r\quad\text{for all }v\in J\cap B_i .
\]
Let $F_m(x)$ be the $q$ of the first such pair, or zero if either search fails.

The error bound on $J\cap B_i$ is independent of the input $x$. Thus $F_m$
depends on only finitely many open-set membership tests. Each indicator
$\mathbf1_U$ is a pointwise limit of continuous functions, namely
$\min(1,n\,d(x,\R\setminus U))$ for $U\ne\R$, and $1$ otherwise.
Any table on finitely many bits is a polynomial in them, by summing the
products of bits or their complements weighted by the table entries.
Substitution therefore gives $F_m$ of Baire class at most one.

For fixed $x$, the first $i$ with $x\in B_i$ is eventually always chosen,
since each smaller index is permanently excluded once its open sets miss $x$.
Relative continuity on $B_i$ supplies a pair for each precision $r$.
Every such pair eventually enters the search, so the attained precision
tends to infinity and $F_m(x)\to F(x)$. This completes \theoremb.\proofmark

\pdfbookmark[2]{Absoluteness of existence}{absolute}
\subhead{Absoluteness of existence}
If forcing adds reals, a ground-model solution has no values at the new
reals. But its scalar witness still works, and \theoremb{} gives a
solution on the new real line.
Can a new real supply a witness where there was none? We shall see
why the answer is no and why forcing plays no special role.

Fix the mode of convergence. Take $I=\omega$ for existence and $I=\Z$
for bijective existence. Fix primitive recursive enumerations of $\mathbb Q$
and $I$ and a primitive recursive pairing function, all provably bijective
in ZF. Writing $(q_m)$ for the enumeration of $\mathbb Q$, code $a$ by
$c_a=\{\langle k,m\rangle:q_m<a_k\}$ and $u$ similarly.

Validity of the codes, nontriviality of $u$ and the row tests are arithmetic.
In each row, for every positive integer $r$, all sufficiently late partial
sums must have modulus below $1/r$. Absolute convergence also requires an integer
bound in each row on the partial sums of absolute values. Narrow enough
rational intervals about the inputs certify a strict inequality for a finite
sum. A non-strict bound excludes a strict violation. By \theoremb{} we need
only quantify over the code for $u$. All four assertions are therefore
uniformly $\Sigma^1_1(c_a)$ over ZF.

\bd{A tree for the scalar problem.} We use the tree argument for
Mostowski's absoluteness theorem~\cite[Theorem~25.4]{Jech}. Put the
arithmetic tests in prenex form. For each existential number quantifier
take the least witness to the remaining formula as a function of the
preceding universal numbers. Combine these functions and the bits of the
code for $u$ into a single member of $\omega^\omega$.

List the universal tests effectively, including checks that the code for
$u$ uses only $0$ and $1$. On a string of length $\ell$ run the first
$\ell$ tests for $\ell$ steps, deferring queries beyond the string.
Keep the string if no test fails. Every failure is eventually detected
and persists under extension. This gives a tree $T$ recursive in $c_a$ with
a branch exactly when the required nonzero sequence exists.

\newpage
\pdfbookmark[2]{Comparing two models of ZF}{models}
\subhead{Comparing two models of ZF}
\key{\bd{Absoluteness corollary.} Let $M$ and $N$ be transitive models of
ZF containing the same code $c_a$ for the coefficients. For either mode
of convergence they agree on whether \eqref{eq:main} has a solution and on
whether it has a bijective solution. Each model uses its own real line.
Neither inclusion of one model in the other nor equality of their ordinal
heights is required.}

\bd{Proof.} Fix one of the four assertions. Both models construct the
same tree $T$. Suppose $M$ has a branch $b$ and $N$ has none.

In $N$ the tree is well-founded under proper extension. Indeed, in a
nonempty subset with no terminal node, start with the node of least
code and repeatedly take the proper extension of least code in the
subset. The union would be a branch. Thus ZF alone gives an ordinal-valued
rank $\rho$ in $N$, strictly decreasing under proper extension.

We can now use $b$ and $\rho$ together in the ambient universe. We obtain
\[
   \rho(b\upharpoonright 0)>\rho(b\upharpoonright 1)>
   \rho(b\upharpoonright 2)>\cdots ,
\]
which is impossible. Interchanging $M$ and $N$ completes the proof.\proofmark

\bd{A common witness.} Apply the argument at each node $s$ to the subtree
of nodes comparable with $s$. The models agree on which nodes extend to
branches. If there is a branch, start with the empty string and always
append the least integer that leaves a branch possible. Both models
obtain the same leftmost branch, hence the same code for a scalar witness.
Each can then construct a solution on its own real line.

For set forcing $\mathbb P\in M$ and $M$-generic $G\subseteq\mathbb P$,
take $N=M[G]$. No homogeneity is needed. The tree, branch and rank
are sets, so the argument also applies to transitive class models of ZF
such as $L[c_a]$ and $V$. If $0^\#$ exists, $L$ and $L[0^\#]$ agree
on all four assertions for every $a\in L$.

\pdfbookmark[2]{End-extensions}{endextensions}
\subhead{End-extensions}
\bd{Observation.} Let $M,N\models\mathrm{ZF}$, and suppose $N$ is an
end-extension of $M$. Thus $M$ is a substructure of $N$ and no set in
$M$ acquires new members in $N$. For each coefficient-sequence code $c_a$ in $M$
the models agree on all four assertions, even if they are externally
ill-founded.

\bd{Proof.} Bounded formulas with parameters in $M$ are absolute, since
their quantifiers have the same ranges. In ZF, by Foundation, the ordinals are
exactly the transitive sets of transitive sets. This condition is bounded.
Thus $\omega^M$ is still the least nonzero limit ordinal in $N$ and has
the same members. The old addition and multiplication tables are still
functions on pairs of these numbers satisfying the recursion equations.
These too are bounded facts. By uniqueness \emph{in $N$}, the two
arithmetics agree even on nonstandard integers.

Code finite strings by numbers. The tree and its extension relation
are arithmetic in $c_a$, so both are the same in the two models.
A branch in $M$ remains a branch in $N$. If $M$ has no branch, it has
a decreasing rank into an ordinal $\alpha$. Given the tree, the extension
relation and $\alpha$, the rank condition is bounded. Thus $N$ still
recognizes both the ordinal and the rank.

The ordinals of $N$ might be ill-founded externally. This time we argue
\emph{inside $N$}. On any branch the ranks would have a least member,
yet the next rank would be smaller.\proofmark

The proof applies to each subtree through a node. Thus the old leftmost
branch, if it exists, still obeys the rule of least possible successor.
By uniqueness in $N$ it is still leftmost.

\newpage
\pdfbookmark[2]{Why the ordinal order alone does not suffice}{ordinalorder}
\subhead{Why the ordinal order alone does not suffice}
Can two models agree on the ordinal order and on every term of a binary
sequence, yet disagree on solvability? With nonstandard integers they can.

\bd{A single gap.} For positive integers $n<m$, put $a_k=0$ for
$n\leq k<m$ and $a_k=1$ elsewhere. Thus
\[
     P_{n,m}(z)=1+z+\cdots+z^{n-1}+\sum_{k\geq m}z^k
               =\frac{1-z^n+z^m}{1-z}\qquad(|z|<1).
\]
Order determines the gap from its endpoints. Solvability depends on addition.

\bd{If $m=2n$, there is no solution even with ordinary convergence.}
Let $u$ satisfy \eqref{eq:rows} on $\omega$. Row zero gives $u_j\to0$
since its coefficients are eventually one. Truncate rows $j$ and $j+1$
at $u_{j+N}$, where $N\ge2n$. Subtracting and letting $N\to\infty$ gives
\[
                   u_j-u_{j+n}+u_{j+2n}=0 .
\]
Adding the same identity with $j+n$ in place of $j$ gives
$u_{j+3n}=-u_j$. Thus $u$ has period $6n$ and tends to zero, so $u=0$.
This rules out even the orbit starting at $1$.

\bd{If $m=2n+1$ and $n$ is even, there is a bijective solution with
absolute convergence.} The numerator $1-z^n+z^{2n+1}$ takes the values
$-1$ and $1$ at $-1$ and $0$, respectively. Thus it has a root $r\in(-1,0)$.
For the bijection $f(x)=rx$ the series in \eqref{eq:main} converges
absolutely to $xP_{n,m}(r)=0$.

\bd{The two models.} Both calculations are proofs in ZF. The periodicity
argument works inside each model even for a nonstandard period.
Assuming the consistency of ZF, compactness for countable languages
gives an $\omega$-nonstandard set model $M$ of ZF.
From outside $M$, choose a nonstandard even $n\in\omega^M$ and put $m=(n+n)^M$.

We use the relabeling idea of Hamkins~\cite{Hamkins}. Externally, the
integers at standard finite distance from $m$ form a convex block of
order type $\Z$ in $\omega^M$. Since $m-n=n$ is nonstandard, $n$ lies
outside the block. Shift the block down one place, fixing every other
ordinal. This order automorphism $\pi$ fixes $n$ and sends $m+1$ to $m$.

The common parameter is the support of the binary sequence. The models
may compute pairing differently, so their cut codes $c_a$ may differ.

In $M$ let $A,B$ be the supports for the gaps $[n,m)$ and $[n,m+1)$,
respectively. Neither is an ordinal, since each omits $n$ but contains
larger integers. Extend $\pi$ to a permutation of the domain of $M$
by interchanging $A$ and $B$ and fixing all other nonordinals. Transport
membership to a model $N$ on the same domain by the rule
\[
                   \pi(x)\in^N\pi(y)\quad\Longleftrightarrow\quad x\in^M y.
\]
Thus $\pi$ is an isomorphism, and the ordinal orders are literally
identical. Since $\pi$ takes $[n,m+1)$ onto $[n,m)$ and $\pi(B)=A$,
we have, for each common natural number $k$,
\[
        k\in^N A\quad\Longleftrightarrow\quad
        \pi^{-1}(k)\in^M B\quad\Longleftrightarrow\quad k\in^M A .
\]
But $\pi(n)=n$ and $\pi(m+1)=m$. Hence
\[
          M\models m=n+n,\qquad N\models m=n+n+1 ,
\]
and $n$ is even in both. For the support $A$, $M$ therefore has no
solution even with ordinary convergence, whereas $N$ has a bijective
solution with absolute convergence. We compare $A$ with itself. The
isomorphism carries $B$ to $A$.\proofmark

What if addition and multiplication agree as well? See \theoremf{} in \S\ref{sec:14}.

\newpage
\sect{7}{Entire functions and bilateral interpolation}
For nonpolynomial entire $P$, \theoremb{} reduces the problem of finding
a bijection to that of finding one bilateral solution of \eqref{eq:rows}
with absolute convergence and $u_0=1$. We shall see that we can prescribe
any finite number of coordinates.

Suppose we have satisfied rows $0,\ldots,n-1$ and wish to correct row $n$.
What happens if we change $u_{p+n}$ by $v$? Reading up the column from
row $n$, we find that the changes in rows $n,n-1,\ldots,0$ are
\[
         a_pv,\quad a_{p+1}v,\quad\ldots,\quad a_{p+n}v .
\]
Thus if $|a_p|$ is large compared with the absolute values of the next
few coefficients,
we can make a prescribed change in row $n$ with very little effect on
the preceding rows. We need such columns arbitrarily far out, since the
coordinates we have already used must be left undisturbed.

\bd{Coefficient condition.} Suppose that for every integer $d\geq1$ and every $\epsilon>0$
there are arbitrarily large $p$ such that
\begin{equation}\label{eq:small}
     a_p\ne0,\qquad |a_{p+s}|<\epsilon |a_p|\quad(1\leq s\leq d).
\end{equation}
Every nonpolynomial entire function satisfies \eqref{eq:small}. For $R>\max(1,1/\epsilon)$
and any cutoff $M$, maximize $|a_p|R^p$ over $p\geq M$. A positive maximum is attained
since the terms tend to zero and infinitely many are positive. Then $|a_{p+s}|\leq
R^{-s}|a_p|$ for all $s\geq1$.

\key{\bd{Interpolation lemma.} Under \eqref{eq:small}, every prescription of finitely many
coordinates on $\Z$ extends to a member of $\V_\Z$ with absolute convergence.}

The \hyperref[app:polya]{Appendix} gives another proof using P\'olya's
theorem. Here we give a direct proof in ZF.

\bd{Proof.} By \eqref{eq:small} there is a least $s$ with $a_s\ne0$.
Replacing $a$ by $(a_{k+s})_{k\geq0}$ preserves \eqref{eq:small} and
merely reindexes the rows on $\Z$. Thus assume $a_0\ne0$.
For an empty prescription take $u=0$. Otherwise translate the prescribed
indices into $[0,b]$ and set all other nonnegative coordinates provisionally to zero.

\bd{Tail columns.} The preceding observation tells us how to make
the errors in earlier rows small. To make them zero we shall correct
them on a fixed set of columns. We first show that a suitable set
can always be found.

Every tail of the columns $(a_{m-i})_{i=0}^n$, $m\geq n$, spans
$\R^{n+1}$. Otherwise some nonzero $c$ annihilates a tail. Let $r$ be the largest
index with $c_r\ne0$. Choose $p$ as in \eqref{eq:small} with $d=\max(1,r)$, far enough out that
column $m=p+r$ is in this tail. Then
\[
    c_r a_p=-\sum_{i<r}c_i a_{p+r-i},\qquad
    |c_r|\leq\epsilon\sum_{i<r}|c_i|.
\]
This fails for small $\epsilon$, also when $r=0$.

\bd{What a correction must accomplish.} Every later block must
contribute zero to each nonnegative row already settled. This controls
the partial sums at the ends of the blocks. To control what happens
\emph{within} the blocks we shall make the sum of the absolute values
small. We include rows $-n,\ldots,-1$ in our estimate, since their
tails too must converge when we come to solve them.

\newpage
\pdfbookmark[2]{Correcting the rows}{correction}
\subhead{Correcting one row at a time}
\bd{Step $n$.} Suppose rows $0,\ldots,n-1$ have sum zero. Let $D$ be
the negative of the current sum in row $n$. We seek a finitely supported
correction $w$, using only columns beyond $b$, $n$ and all previous
blocks. Its sums in rows $0,\ldots,n$ are to be $(0,\ldots,0,D)$,
and we also require
\begin{equation}\label{eq:block}
      \sum_{m>n}|a_{m-i}w_m|<2^{-n}\qquad(-n\leq i<n).
\end{equation}
If $D=0$ take $w=0$. If $n=0$ and $D\ne0$, use a single column $m>b$
with $a_m\ne0$ and put $w_m=D/a_m$.

Suppose $n\geq1$ and $D\ne0$. First fix basis columns $m_0,\ldots,m_n$
as above and let $B_{i\ell}=a_{m_\ell-i}$ for $0\leq i,\ell\leq n$.
Farther out use column $p+n$ with multiplier $D/a_p$. Its contribution
to row $n$ is exactly $D$. In the other rows under consideration it is
\[
         e_i=D\frac{a_{p+n-i}}{a_p}\qquad(-n\leq i<n).
\]
The subscripts in the numerator run from $p+1$ to $p+2n$. Thus
\eqref{eq:small} with $d=2n$ makes $|e_i|\leq|D|\epsilon$ throughout.

Use multipliers $-B^{-1}(e_0,\ldots,e_{n-1},0)^{\mathsf T}$ on the basis columns. This
cancels the errors in earlier nonnegative rows and leaves row $n$ unchanged. Each sum in
\eqref{eq:block} is at most $(1+C)|D|\epsilon$, where
\[
       C=\max_{-n\leq i<n}\sum_{\ell=0}^n |a_{m_\ell-i}|
                  \sum_{r=0}^{n-1}|(B^{-1})_{\ell r}|.
\]
Since the basis is fixed first, $C$ is independent of $p$. Take $\epsilon$ small enough to
obtain \eqref{eq:block}.

\bd{Completion.} The corrections have pairwise disjoint supports beyond $b$,
so each coordinate is changed at most once. For fixed $i$, \eqref{eq:block}
bounds the sum of absolute values within each block for $n\geq\max(1,-i,i+1)$.
Thus each row converges absolutely on the nonnegative columns, and we may
sum by blocks. For each $i\geq0$, the sum in row $i$ through stage $i$ is
zero, and every later correction contributes zero to that row.

It remains to solve the negative rows. Having found all coordinates
of index greater than $-m$, put
\[
     u_{-m}=-a_0^{-1}\sum_{k\geq1} a_k u_{k-m}.
\]
Only finitely many negative indices occur on the right. The convergence
on the nonnegative indices was ensured by \eqref{eq:block}. This choice
settles row $-m$ and has no effect on any row already settled.

Translate back to the original indices. To be explicit about choice, when $n\geq1$ and $D\ne0$ take the first
suitable basis tuple in a fixed enumeration. With $C$ now fixed, take
the first $\epsilon$ in $1,1/2,1/4,\ldots$ with
$(1+C)|D|\epsilon<2^{-n}$ and then the least $p$ satisfying
\eqref{eq:small} for $d=2n$ with $p+n>\max_{0\le\ell\le n}m_\ell$.
For a single column take the least suitable $m$. This proves the lemma.\proofmark

\newpage
\pdfbookmark[2]{Proof of Theorem A and the exponential example}{deduction}
\subhead{Proof of Theorem A}
For nonpolynomial entire $P$, the interpolation lemma gives $u\in\V_\Z$
with $u_0=1$ and absolute convergence. If $P$ is a polynomial with a
nonzero complex root $\lambda$, take $u_j=\re(\lambda^j)$ on $\Z$.
Row $j$ is $\re(\lambda^jP(\lambda))=0$. In both cases \theoremb{}
gives a bijection with the common cover for all integer iterates.

By the fundamental theorem of algebra the remaining nonconstant polynomials
are monomials $cz^d$. They force $f^{\circ d}=0$, so the zero map works
and no bijection can. This proves \theorema.\proofmark

Every map solves the zero polynomial equation. A nonzero constant admits no solution.

\subhead{Orbits in the absence of zeros}
What becomes of the familiar argument that a series with no zeros can
be cancelled by multiplying by its reciprocal? Let $P$ be entire and
zero-free. The growth theorem of von Koch in \S\ref{sec:2} tells us that
for any solution of \eqref{eq:main} and any $x\ne0$,
\begin{equation}\label{eq:growth}
      \limsup_{k\to\infty}|f^{\circ k}(x)|^{1/k}=\infty.
\end{equation}

For the case we need we can see this directly. Suppose $u\in\V_\omega$
and $|u_n|\leq CR^n$ with $C,R>0$. Write $1/P(z)=\sum_{j\geq0}b_jz^j$.
Multiply row $j$ by $b_j$ and add. Since both series are entire,
\[
   \sum_{j,k\geq0}|b_j a_k u_{j+k}|
       \leq C\left(\sum_{j\geq0}|b_j|R^j\right)
              \left(\sum_{k\geq0}|a_k|R^k\right)<\infty .
\]
We may therefore collect the terms for which $j+k=n$. The coefficient
of $u_n$ is the coefficient of $z^n$ in $(1/P)P=1$. Hence
\[
       0=\sum_{n\geq0}u_n\sum_{j=0}^n b_j a_{n-j}=u_0 .
\]
The same argument applied to each shift gives $u=0$. For the orbit of
$x\ne0$ this is impossible. A finite upper limit in \eqref{eq:growth}
would give just such an exponential bound.

\subhead{The exponential equation}
For $P(z)=e^z$, \theorema{} answers our opening question affirmatively.
Let $f$ be any solution, even one for which only ordinary convergence
is assumed. Put $u_k=f^{\circ k}(x)$. Convergence at $f^{\circ2}(x)$
implies $u_k/(k-2)!\to0$, so
\[
       \frac{|u_k|}{k!}=o\left(\frac{1}{k(k-1)}\right).
\]
Thus the convergence is absolute at every $x$. Is this enough to
justify the preceding cancellation?

\newpage
\pdfbookmark[2]{Summing by rows and by diagonals}{diagonals}
\subhead{Summing by rows and by diagonals}
Fix $x\ne0$. We first determine the radius of convergence of
\[
            F_x(w)=\sum_{k\geq0}\frac{u_k}{k!}w^k.
\]
It is at least one by convergence at $1$. If it were larger, we could
differentiate at $1$ and use \eqref{eq:main} at $f^{\circ j}(x)$ to get
\[
      F_x^{(j)}(1)=\sum_{k\geq0}\frac{u_{j+k}}{k!}=0\qquad(j\geq0).
\]
Analyticity would imply $F_x(0)=0$, whereas $F_x(0)=x$. Thus the radius
is exactly one.

Now multiply row $j$ by $(-1)^j/j!$, the coefficient of $z^j$ in $e^{-z}$.
Summing first along each row gives
\[
       \sum_{j\geq0}\frac{(-1)^j}{j!}
          \left(\sum_{k\geq0}\frac{u_{j+k}}{k!}\right)=0.
\]
The sum along the diagonal $j+k=n$ is
\[
        \frac{u_n}{n!}\sum_{j=0}^n(-1)^j\binom nj .
\]
This vanishes for $n>0$. Summing by diagonals therefore gives $u_0=x$.
Every row converges absolutely, but the sum of the absolute values of
\emph{all} the terms is
\[
       \sum_{n\geq0}\frac{|u_n|}{n!}\sum_{j=0}^n\binom nj
         =\sum_{n\geq0}\frac{2^n|u_n|}{n!}=\infty ,
\]
since $F_x$ has radius one.

\bd{An explicit bilateral sequence.} The radius argument suggests
another way to find a scalar solution. We want a function analytic
in the open unit disk and nonzero at zero, whose derivatives of every
order, including order zero, tend to zero at $1$. We must also check
that their Taylor series converge there. We use Eremenko's
function~\cite{Eremenko}.

On $|w|<1$ put $A=(1-w)^{-1/2}$ using the principal branch, and
$F(w)=e^{-A}$. Since $A'=A^3/2$, every derivative of $F$ is a polynomial in $A$ times
$e^{-A}$. The bound $\re A\geq |A|/\sqrt2$ shows that all derivatives are bounded and tend
to zero as $w\to1$ within the disk. We now define a new sequence by $u_j=F^{(j)}(0)$ for $j\geq0$.
Its terms are real by conjugation symmetry.

Apply Cauchy's estimates to $F^{(j+2)}$ on circles of radii increasing to $1$. For $k\geq2$ we get
\[
         \frac{|u_{j+k}|}{k!}\leq
         \frac{\|F^{(j+2)}\|_\infty}{k(k-1)}.
\]
Thus the Taylor series of $F^{(j)}$ converges uniformly on the closed disk. Its value at
$1$ equals the radial limit, so $\sum_{k\geq0}u_{j+k}/k!=0$ for every $j\geq0$, yet
$u_0=e^{-1}$.

Extend $u$ to $\Z$ by setting $u_{-m}=-\sum_{k\geq1}u_{k-m}/k!$ successively
for $m\geq1$. Only $m-1$ negative indices occur on the right, and the
remaining absolute sum $\sum_{\ell\geq0}|u_\ell|/(\ell+m)!$ is bounded by that
of row zero. Thus \theoremb{} gives a bijective solution of \eqref{eq:main}.

\newpage
\sect{8}{What changes at finite radius}
The conclusion of \theorema{} can fail at radius one. Take $P(z)=1/(1-z)$.
In this all-ones example of Combes~\cite[p.~262]{Combes57}, row $j$ says
that the tail beginning at $u_j$ sums to zero. Row $j+1$ says the same
of the next tail. Subtracting gives $u_j=0$ for every $j$, so there is
no solution of \eqref{eq:main}.

\subhead{Two zero-free series on the closed disk}

Does the answer change if the series converges absolutely on the boundary
and $|P|$ stays bounded away from zero throughout the disk? We give two
power series with these properties and opposite answers to the existence
question.

\key{Both power series have radius $1$, positive nonincreasing coefficients, $a_0=1$ and
$\sum_{n\geq1}a_n<1$. Both are therefore zero-free on the closed unit disk. The first
admits a bijective solution with absolute convergence. The second admits no solution even
with ordinary convergence.}

For the first series we arrange occasional abrupt drops in the coefficients,
as suggested by \eqref{eq:small}. For the second we let the successive
ratios increase, so that Combes's theorem applies.

\bd{Example 1.} Put $a_0=1$ and $a_n=4^{-k^2}$ for $2^{k-1}\leq n<2^k$, $k\geq1$. The bound
$|\log a_n|/n\leq k^2\log(4)/2^{k-1}$ gives $a_n^{1/n}\to1$. The total mass in block $k$ is
$2^{k-1}4^{-k^2}\leq4^{-k}$, so the tail mass is at most $1/3$. At the last index $p=2^k-1$
of that block,
\[
        \sup_{s\geq1}\frac{a_{p+s}}{a_p}=4^{-2k-1}\longrightarrow0.
\]
Thus \eqref{eq:small} holds. The interpolation lemma supplies a nonzero bilateral sequence
with absolute convergence. By \theoremb{} there is a bijective solution of Baire class at
most $2$.

\bd{Example 2.} Take $a_n=(n+1)^{-2}$. Its tail mass is less than
$\sum_{n\geq1}1/(n(n+1))=1$. The successive ratios $(n/(n+1))^2$ increase to $1$, which
gives radius one. Combes's theorem in \S\ref{sec:2} forces $\V_\omega=\{0\}$,
so \eqref{eq:main} has no solution.

\subhead{Ordinary and absolute convergence can differ}
Let $B(z)=\sum_{n\geq0}z^n/(n+1)$ and $P(z)=(1+z)B(z)$. Put $b_n=1/(n+1)$ for $n\geq0$ and
$b_{-1}=0$. Then $a_n=b_n+b_{n-1}$. At $-1$ the partial sums telescope to
$\sum_{n=0}^N(-1)^n a_n=(-1)^N b_N$. Thus $f(x)=-x$ is a bijective solution of
\eqref{eq:main} with ordinary convergence.

Since $a_n\sim 2/n$, this power series has radius one and the convergence
at $-1$ is conditional. To exclude every possible solution with absolute
convergence, it suffices by \theoremb{} to rule out nonzero one-sided sequences.

Suppose $u$ satisfies \eqref{eq:rows} absolutely. Both contributions to $a_n$ are
nonnegative, so the two resulting series may be split and reindexed absolutely. This gives
\[
       0=\sum_{k\geq0} b_k (u_{j+k}+u_{j+k+1}).
\]
Thus $v_j=u_j+u_{j+1}$ satisfies the equations for $B$ with absolute convergence. The
ratios $b_n/b_{n-1}=n/(n+1)$ increase, so Combes's result gives $v=0$. Hence
$u$ alternates with constant modulus. Since $\sum_n a_n$ diverges, absolute convergence
forces $u=0$. By \theoremb{}, \eqref{eq:main} has no solution with absolute convergence.

\newpage
\sect{9}{Sharpness of the Baire class bound}
A single quadratic shows that the uniform bound in \theoremb{} cannot
be lowered, even for one prescribed iterate of nonzero order.

\phantomsection\label{thm:C}
\key{\bd{Theorem C (Sharpness).} Put $Q(z)=2z^2-z+2$. For every solution of
\[
       2f^{\circ 2}(x)-f(x)+2x=0\qquad (x\in\R)
\]
each positive iterate is unbounded above and below on every nonempty open
interval. The same holds for negative iterates of a bijective solution.
There is a bijective solution for which every iterate of nonzero order
has Baire class exactly two.}

\bd{Proof.} Put $\theta=\arccos(1/4)$. The roots of $Q$ are $e^{\pm i\theta}$.
If $\theta/\pi$ were rational, $2\cos\theta=1/2$ would be a sum of two roots
of unity and hence an algebraic integer. This is impossible for $1/2$.

The two roots suggest a rotation through $\theta$. Can we see this
rotation in an orbit of $f$? We want $x$ and $f(x)$ to be the first
coordinates of a point
and its image under rotation through $\theta$. Put $c=\cos\theta$ and
$s=\sin\theta$. Since $\re(e^{i\theta}(x+iy))=cx-sy$, the point must be
\[
          z(x)=x+i\,\frac{cx-f(x)}s.
\]
For this to work all along the orbit, rotation through $\theta$ must
carry $z(x)$ to $z(f(x))$. The first coordinate of $e^{i\theta}z(x)$ is already $f(x)$. For the second coordinates, the equation
$f^{\circ2}(x)=2cf(x)-x$ gives
\[
      \frac{cf(x)-f^{\circ2}(x)}s
           =sx+c\,\frac{cx-f(x)}s .
\]
Thus $z(f(x))=e^{i\theta}z(x)$, and $f^{\circ n}(x)=\re(e^{in\theta}z(x))$
for $n\geq0$, also for $n<0$ if $f$ is bijective. Each individual orbit
is bounded by its own radius $R=|z(x)|$.

Fix $m>0$, or any $m\ne0$ for a bijection. We shall use a single orbit to locate points in the closure of the graph
of $f^{\circ m}$. For $n\geq0$ put $w=e^{in\theta}z(x)$. The pair
\[
    \big(\re w,\re(e^{im\theta}w)\big)
      =\big(f^{\circ n}(x),f^{\circ(n+m)}(x)\big)
\]
lies on that graph. For $R>0$ these $w$ are dense on the circle of radius
$R$ since $\theta/\pi$ is irrational. For $|t|<R$ take limits at
$w=t\pm i\sqrt{R^2-t^2}$. The closure of the graph contains both points
\[
      \left(t,\ t\cos(m\theta)\ \pm\ \sin(m\theta)\sqrt{R^2-t^2}\right).
\]
As $x$ varies, the radii $R\geq|x|$ are unbounded. Since $\sin(m\theta)\ne0$,
every neighborhood of $t$ contains inputs giving arbitrarily large positive
and negative values.

If continuous $g_n$ converge pointwise to $g$, the closed sets
$\bigcap_n\{x:|g_n(x)|\leq k\}$ for positive integers $k$ cover $\R$.
One has nonempty interior by the nested balls argument in \S\ref{sec:4}.
Hence $g$ is bounded on some open interval. No iterate considered above
can be of Baire class at most one. The bijection supplied by
\theorema{} with the common cover of \theoremb{} attains the bound.\proofmark

\newpage
\pdfbookmark[2]{Sharpness for a nonpolynomial series}{sharpseries}
\subhead{Sharpness for a nonpolynomial series}
The preceding proof used only a quadratic. Can we obtain the same
phenomenon with infinitely many nonzero coefficients? We multiply the
quadratic by the series in Example~2 of \S\ref{sec:8}, whose scalar equations
have only the zero solution.

Let $b_k=(k+1)^{-2}$ for $k\geq0$ and $b_k=0$ for $k<0$. The series
$P(z)=Q(z)\sum_{k\geq0}b_kz^k$ has coefficients
$a_k=2b_k-b_{k-1}+2b_{k-2}\sim 3/k^2$, so it has radius one.
Its iterative equation has exactly the same solutions as that of $Q$,
in either convergence mode.

For an orbit $u$ put $v_j=2u_j-u_{j+1}+2u_{j+2}$. In \S\ref{sec:8} we split an
absolutely convergent sum. Here we want to allow ordinary convergence,
so we keep the two boundary terms until we have passed to the limit.
Direct multiplication gives
\[
 \sum_{k=0}^N b_kv_{j+k}
   =\sum_{k=0}^N a_ku_{j+k}
      +(2b_{N-1}-b_N)u_{j+N+1}+2b_Nu_{j+N+2}.
\]
If the rows for $P$ converge to zero, both boundary terms vanish in the
limit, since $a_k u_{j+k}\to0$ and the two multipliers divided by
$a_{N+1}$ and $a_{N+2}$ tend to $1/3$ and $2/3$. Combes's theorem for
$b$ gives $v=0$. Conversely, every orbit for $Q$ is bounded. The same
identity then gives zero rows for $P$, and $\sum_k|a_k|<\infty$ gives
absolute convergence. Thus the sharp bound persists for this infinite
series of iterates.\proofmark

\sect{10}{Prescribing the exact group of rotations}
For a solution of the quadratic equation in \S\ref{sec:9}, rotation through
$\theta$ carries the graph $\{z(x):x\in\R\}$ into itself. For a bijection
it carries the graph onto itself. Which groups of rotations occur as the
\emph{full} group preserving a graph?

Identify the plane with $\C$ and let $\T=\{h\in\C:|h|=1\}$ act by
multiplication. For $g\colon\R\to\R$ write $G_g=\{x+i g(x):x\in\R\}$.
All rotations here have center zero.

\phantomsection\label{thm:D}
\key{\bd{Theorem D (Rotation groups).} For every countable subgroup
$\Gamma\leq\T$ there is a function $g\colon\R\to\R$ of Baire class at most
two such that
\[
          \{h\in\T:hG_g=G_g\}=\Gamma.
\]
If $\Gamma$ is infinite, every function whose graph is invariant under
$\Gamma$ is unbounded above and below on every nonempty open interval.
In this case the bound is optimal.}

\bd{Connection with Theorem C.} For any $\theta$ with $s=\sin\theta\ne0$,
put $c=\cos\theta$. Rotation sends $x+ig(x)$ to
\[
        (cx-sg(x))+i(sx+cg(x)).
\]
Thus $e^{i\theta}G_g=G_g$ exactly when $f(x)=cx-sg(x)$ is bijective and
$g(f(x))=sx+cg(x)$. Substitution gives $f^{\circ2}-2cf+\operatorname{id}_{\R}=0$.
Conversely, given a bijective solution of this equation, the calculation
in \S\ref{sec:9} gives the invariant graph with $g(x)=(cx-f(x))/s$.
For the quarter-turn $\theta=-\pi/2$ we have $g=f$, as in \S\ref{sec:3}.

\newpage
\pdfbookmark[2]{Proof of Theorem D}{thegraph}
\subhead{Proof of Theorem D}
For $\Gamma=\{1\}$ take $g(x)=|x|$ and for $\Gamma=\{1,-1\}$ take
$g(x)=0$. Otherwise fix an enumeration of $\Gamma$ and use the distinct
forms $p_h(x,y)=\re(h(x+iy))$ for $h\in\Gamma$. The forms independent of
$y$ correspond to $H=\Gamma\cap\R\subseteq\{1,-1\}$. Multiplication by
$H$ permutes the others. Thus the partition construction of \S\ref{sec:5}
applies, without any need for a successor operation.

A union of $\Gamma$-orbits has every prescribed symmetry. How can we
exclude any others? It suffices that one circle of positive radius
meet the graph in just one orbit $\Gamma z$. Indeed, any rotation $h$
preserving the graph must then satisfy $hz\in\Gamma z$, so $h\in\Gamma$.
We shall arrange this on every occupied circle of positive radius.

\bd{Separating radii.} We strengthen the separation lemma of \S\ref{sec:5}.
Keep $X$ and $x(t)$, and work in the nonempty closed subspace where
$y(t)\geq1$ everywhere. The previous open dense conditions remain
relatively open and dense. Before each perturbation increase $y$ slightly
on the one or two copies involved, and make the perturbation smaller
than the increase.

In addition require $r(t)=x(t)^2+y(t)^2$ to be injective. For every pair of
disjoint clopen cylinders $U,V$, ask that $r[U]$ and $r[V]$ be disjoint.
These countably many conditions are open by compactness. For density,
fix $\epsilon>0$ and partition $U$ and $V$ into finitely many clopen
cells $A$ on which $r$ has oscillation less than $\epsilon$. Choose distinct rationals
$c_A$ strictly between $\max_A r$ and $\max_A r+\epsilon$.
On $A$ put $y'(t)=\sqrt{c_A-x(t)^2}$. Both $c_A-\max_A r$ and
$\max_A r-r(t)$ are less than $\epsilon$, so $0<c_A-r(t)<2\epsilon$.
Also $y'(t)>y(t)\ge1$, so $y'(t)+y(t)\ge2$. Hence
\[
     0<y'(t)-y(t)=\frac{c_A-r(t)}{y'(t)+y(t)}<\epsilon.
\]
Leave $y$ unchanged elsewhere. The squared radii on different cells are
now distinct. This proves density. Any two codes lie in disjoint
cylinders if they are distinct, so the nested balls construction gives
the required injectivity together with the earlier conditions.

\bd{The graph.} Put $z_t=x(t)+iy(t)$ and use the selection of \S\ref{sec:5}. Form the set
\[
          G=\{0\}\cup\bigcup_{t\ \mathrm{selected}}\Gamma z_t .
\]
Each nonzero real has a unique expression $P_h(t)=\re(hz_t)$ with $t$
selected. No such real part vanishes. Thus $G$ is the graph of a function
$g$ on $\R$. As in \S\ref{sec:6} the first coordinate determines the code.
Now we use it to recover the second coordinate. The common cover lemma with $Q_h(t)=\im(hz_t)$ and $g(0)=0$ gives the
Baire class bound.

Each occupied circle of positive radius meets $G$ in exactly one orbit,
by injectivity of $r$. Thus the group of rotations preserving $G$ is
exactly $\Gamma$.

Finally, let $\Gamma$ be infinite and consider \emph{any} graph invariant
under $\Gamma$. In a finite subdivision of the circle into equal arcs two
distinct elements of $\Gamma$ lie in the same arc. Taking quotients gives
arbitrarily small positive angles, whose multiples show that $\Gamma$ is
dense. The closure of the graph therefore contains the entire circle
through each of its points. These circles have unbounded radii, since the
domain is all of $\R$. For fixed $t$, circles of radius $R>|t|$ meet the
vertical line at $t$ at heights $\pm\sqrt{R^2-t^2}$. This gives both
assertions of unboundedness and excludes Baire class one as in
\S\ref{sec:9}.\proofmark

\newpage

\sect{11}{The complexity of solvability}
We associated a tree with a sequence of coefficients in \S\ref{sec:6}.
Could we have used a particularly simple class of trees, one for which
there is a Borel test for the existence of a branch? We shall show that
the problem for arbitrary trees can be recovered from each of our four
questions about coefficients.

Let $m=\mathrm{o}$ denote ordinary convergence and $m=\mathrm{a}$ absolute
convergence. Write $\sol_m$ for the set of
$a\in\R^\omega$ for which \eqref{eq:main} has a solution in mode $m$.
Write $\sol_m^{\mathrm{bij}}$ when we require a bijection. Give $\R^\omega$
the product topology. We shall also use the space $\cuts\subseteq2^\omega$
of valid codes
\[
        c_a=\{\langle k,j\rangle:q_j<a_k\}
\]
with its relative Borel sets. The pairing and the enumeration of the
rationals are fixed as in \S\ref{sec:6}.

\subhead{The two reductions}
A tree on $\omega$ is a set of finite sequences of natural numbers containing
the empty sequence and closed under initial segments. A branch is an
element of $\omega^\omega$ all of whose finite initial segments belong to
the tree. The space $\Tr$ of trees is a closed subspace of
$2^{\omega^{<\omega}}$. Write $\IF$ for the set of trees with a branch.

It matters that a tree may branch infinitely. The tree of strictly
decreasing finite sequences of natural numbers has nodes of every
finite length, yet has no branch. Our construction must distinguish such
a tree from one in which the nodes at successive levels can be chosen
along a single path.

\phantomsection\label{lem:tree}
\key{\bd{Tree lemma (ZF).} For each mode $m$ there is a continuous map
$T\mapsto a^m(T)$ from $\Tr$ into $\R^\omega$. Each bit of the code for
$a^m(T)$ is arithmetic in $T$, uniformly in the bit position. For the
coefficients $a^m(T)$, with convergence in mode $m$, we have
\[
 \begin{aligned}
    T\in\IF&\ \Longrightarrow\ \V_\Z\ne\{0\},\\
    T\notin\IF&\ \Longrightarrow\ \V_\omega=\{0\}.
 \end{aligned}
\]
For absolute convergence the coefficients are positive integers and
the radius is zero. For ordinary convergence the coefficients tend to
a nonzero limit and the radius is one. In the latter construction there
is never a solution with absolute convergence.}

One map suffices for two questions. A branch gives a bilateral sequence
and hence a bijection by \theoremb. Conversely, \emph{any} solution gives
a nonzero one-sided sequence by taking the orbit of $1$. Thus
\begin{equation}\label{eq:tree}
 T\in\IF\quad\Longleftrightarrow\quad a^m(T)\in\sol_m^{\mathrm{bij}}
     \quad\Longleftrightarrow\quad a^m(T)\in\sol_m .
\end{equation}
In particular, in ZF each of the four questions on codes and the branch
question reduce to one another by arithmetic formulas. We prove the
\treelm{} in \S\S\ref{sec:12}--\ref{sec:13}. First we give its consequence
for the four sets.

\newpage
\topic{Complete analytic sets of coefficients}{complexity}
Here we use the usual ZFC setting of descriptive set theory. Recall that
a set in a Polish space is \emph{analytic} if it is the projection of
a closed subset of the product with $\omega^\omega$. Equivalently one may
project a Borel set with a Polish space of witnesses. We write $\Sig$ for the
class of analytic sets. An analytic set $B$
is \emph{complete analytic} under Borel reductions if for every analytic
set $A$ in a Polish space $X$ there is a Borel map $h$ into the space
of $B$ such that $A=h^{-1}(B)$.

\phantomsection\label{thm:E}
\key{\bd{Theorem E (Analytic completeness, ZFC).} In $\R^\omega$ each of the sets
\[
     \sol_{\mathrm{o}},\quad\sol_{\mathrm{o}}^{\mathrm{bij}},\quad
     \sol_{\mathrm{a}},\quad\sol_{\mathrm{a}}^{\mathrm{bij}}
\]
is $\Sig$-complete under Borel reductions. This also holds for their images in $\cuts$.}

\bd{Proof.} First consider pairs $(a,u)\in\R^\omega\times\R^I$, with
$I=\omega$ or $\Z$. The requirement that $u$ be a nonzero solution of
\eqref{eq:rows} is Borel. Indeed, the finite sums in a row are continuous
in the pair, and convergence to zero uses only countable unions and
intersections of tests on these sums. In the absolute case we also
require a bound in each row on the partial sums of the absolute values.
By \theoremb{}, projecting onto the first coordinate gives precisely
the set in question.

We recall why every analytic set reduces to $\IF$ (compare
\cite[pp.~43--44]{Marker}). Let $A$ be the projection of a closed set
$F\subseteq X\times\omega^\omega$ and fix a compatible metric $d$ on $X$.
Put the empty sequence in $T_x$. For a nonempty string $s$ put $s$ in
$T_x$ if some $(y,b)\in F$ satisfies
\[
                     d(x,y)<2^{-|s|},\qquad b\upharpoonright |s|=s .
\]
This defines a tree. For fixed $s$ the test on $x$ is open, so
$x\mapsto T_x$ is Borel. If $(x,b)\in F$, then $b$ is a branch. Conversely,
if $b$ is a branch, every neighborhood of $(x,b)$ meets $F$. Closedness
gives $(x,b)\in F$.

Composing $x\mapsto T_x$ with the appropriate map in \eqref{eq:tree}
proves completeness. Finally, $\cuts$ is a $G_\delta$ subset of $2^\omega$. Each
coordinate must code a nonempty proper downward closed set of rationals
with no greatest element. These are countably many open conditions.
Under $a\mapsto c_a$, prescribing a bit to be $1$ gives the open condition
$q_j<a_k$, and prescribing it to be $0$ gives the closed condition $a_k\le q_j$.
Thus the map is Borel. Its inverse is Borel too. For example, $a_k<r$ for
rational $r$ just when some $q_j<r$ is missing from the $k$th cut.
This transfers both conclusions to codes.\proofmark

In particular, none of the four sets is Borel, since $\IF$ is
not Borel~\cite[p.~44]{Marker}. Already the radius-one family in the
\treelm{} suffices for both questions about ordinary convergence, and
the positive integer family of radius zero for both questions about
absolute convergence.

The continuity in the \treelm{} concerns the real coefficients. A single
cut bit can change as a coefficient approaches a rational. For the
comparison of models in \S\ref{sec:14} we need the other assertion of
the lemma, the uniform arithmetic definition of the bits.

\newpage
\sect{12}{Absolute convergence and paths through a tree}
We return to ZF. Fix a tree $T$. In \S\ref{sec:7} we corrected one row at
a time. Here we associate a finite block of rows with each vertex. Using a child's
block and a small correction on earlier coordinates, we
shall move an error from the parent's block to the child's. A branch will let us
continue indefinitely. To
exclude solutions when there is no branch, we must also control the effect
of a block on rows other than its parent's.

\subhead{Numbering and normalization}
Number all finite strings by natural numbers, putting the empty string
first and each parent before its children. For example, use $0$ for the
root and $1+\langle p,k\rangle$ for the $k$th child of $p$, with Cantor
pairing. Retain the parent of every nonroot vertex in $T$. Attach every
omitted vertex to the root as a leaf. The new tree has vertex set $\omega$
and has a branch exactly when $T$ does.

We choose nondecreasing positive integers $a_n$ with $a_0=1$. Put $x_n=a_n u_n$.
Absolute convergence of row zero requires $x\in\ell^1$. For positive rows multiply
row $j$ by $a_j$ to get the matrix
\[
         B_{jn}=\frac{a_j a_{n-j}}{a_n}\quad(1\le j\le n),
       \qquad B_{jn}=0\quad(n<j).
\]
Its diagonal is one and each row is bounded by $a_j$. We work first on positive
coordinates and then set $x_0=-\sum_{n\ge1}x_n$.

\subhead{Intervals and the extra coordinate}
Set $J_0=\emptyset$, $d_0=0$, $R_0=1$. For a positive vertex $t$ with parent $p$, put
\[
  L_t=d_{t-1}+2,\qquad d_t=L_t+d_p+1,\qquad J_t=[L_t,d_t]\cap\omega .
\]
Thus one index $d_{t-1}+1$ precedes each block. We call it a spacer. It lies in no
block. In particular $d_p+1<L_t$. For positive integers $C_t,R_t$ chosen below, set
\[
                 a_{L_t+r}=C_t R_p^r\qquad(0\le r\le d_p+1).
\]
Write $D_t=B[J_t,J_t]$ and let $A_t$ be the principal submatrix on the positive
indices less than $L_t$. Both are invertible upper triangular matrices. In local
indices,
\[
                 (D_t)_{v r}=a_{r-v}/R_p^{r-v}\qquad(0\le v\le r).
\]
This uses only earlier coefficients. In particular $D_t$ is independent of $C_t$ and $R_t$.

\subhead{The action on earlier rows}
Write the rectangle with $1\le j<L_t$ and columns $L_t+r$ as $U_t+E_t$, where
\[
  (U_t)_{jr}=\begin{cases} a_j/R_p^j & j\le r,\\ 0& j>r.\end{cases}
\]
For $j\le r$, both coefficients in $a_{L_t+r-j}/a_{L_t+r}$ are in the new block.
Thus $E_t$ vanishes there. For $j>r$, $L_t+r-j<L_t$, so the remaining entries are
proportional to $1/C_t$. The point of $U_t$ is that each row reads a tail sum of
the new coordinates.

\newpage
\topic{Choosing the coefficients}{bounds}
An off-diagonal entry $B_{ij}$ lets coordinate $j$ affect row $i$. Draw
an edge from $i$ to $j$ of weight $B_{ij}$ for $i<j$. Once column $j$
is known put
\[
 W_j=1+\sum_{1\le i<j}W_iB_{ij},\qquad
 \epsilon_j=2^{-j-3}/W_j .
\]
$W_j$ is the sum of the products of edge weights over all strictly increasing
finite paths ending at $j$, including the empty path of weight one.

At a spacer $n$ take $a_n\ge a_{n-1}$ large enough that
$B_{jn}\le\epsilon_j$ for $1\le j<n$. At block $t$ first choose
$R_t\ge1$ so that $a_j/R_t^j\le\epsilon_j$ for $1\le j<L_t$.
We want to cancel a residual at small cost, suppress unwanted edges,
and control the corrections even after shifting indices. For these three
purposes choose $C_t\ge\max(a_{L_t-1},2^{d_t^2})$ so that
\begin{equation}\label{eq:bounds}
 \begin{split}
 \min_{j\in J_t} a_j/R_t^j &\ge 8R_t^t\norm{D_t}_1,\\
 (E_t)_{jr}&\le\epsilon_j\quad(1\le j<L_t),\\
 \norm{P_{t,s}A_t^{-1}E_t}_1&\le1\quad(0\le s<L_t).
 \end{split}
\end{equation}
Here matrix norms are induced by $\ell^1$, and $P_{t,s}$ is diagonal on the
earlier coordinates, with entry $a_{n+s}/a_n$ if $n+s<L_t$ and zero otherwise. In
particular $P_{t,0}=I$. All tests are finite rational calculations. With $R_t$
fixed, increasing $C_t$ makes the first minimum arbitrarily large and the other
left sides arbitrarily small. Always take the least eligible integers.
Each coefficient uses only finitely many queries to $T$, giving continuity.
The same algorithm computes every coefficient from its index and $T$.
Coding its finite computations by numbers gives a uniform arithmetic test
for the cut bits. Since $a_{L_t}\ge2^{d_t^2}$, the radius is zero.

\subhead{When there is no branch}
Call an edge $j\to n$, $j<n$, \emph{allowed} if both indices lie in one block, or
if $n\in J_t$ and $j$ lies in the parent block $J_p$ or is the spacer $d_p+1$
immediately following it. For $p=0$ only spacer $1$ is available.
Every other edge has weight at most $\epsilon_j$. For $E_t$ and spacer
columns this was imposed directly. For $U_t$ we
have $j\le r\le d_p+1$, so an edge outside the allowed set must have $j<L_p$ with
$p>0$. The choice of $R_p$ gives the bound.

An infinite allowed path would give a branch. It can visit a spacer only at its
start, and it eventually leaves every finite block it visits. Each change of block
then follows a parent-child edge. Prepend the ancestors of the first block. Hence
the allowed relation is well-founded in the forward direction. A nonempty subset
without a terminal point would give a path by least successors.

If $Bx=0$ and $X=\sum_{j\ge1}|x_j|<\infty$, then
\[
           |x_j|\le X\epsilon_j+
                \sum_{j\to n\ {\rm allowed}}B_{jn}|x_n|.
\]
Let $V_j$ be the sum over finite allowed paths starting at $j$ of their weight
times $\epsilon_i$ at the endpoint $i$. Include the empty path. Grouping by
endpoint gives $\sum_j V_j\le\sum_i W_i\epsilon_i=1/8$. Grouping by first edge
gives $V_j=\epsilon_j+\sum_{j\to n\ {\rm allowed}} B_{jn}V_n$. Well-founded
induction in the displayed inequality now yields $|x_j|\le XV_j$. Hence $X\le
X/8$, so $x=0$, including coordinate zero.

\newpage
\topic{Following a branch}{blockbranch}
Suppose there is an infinite branch. We build a sequence of finite vectors along
its positive vertices. At a given stage the only possibly nonzero rows of $Bx$ are
in the current block $J_p$. Write $w$ for the coordinates just put on this block
and $y=D_pw$ for the residual. We maintain
\[
                         \sum_{j\in J_p}y_j=0 .
\]
We index $y$ by its actual row numbers. The reason for keeping the sum
zero will appear when we solve the negative rows. It will force certain
corrections to vanish just before a jump in the coefficients.

\bd{Starting the construction.} In the first positive block choose a unit vector
in $\ell^1$ norm whose image under $D_p$ has sum zero. For instance, pull back the
difference of the first two coordinate vectors and normalize. There are at least
two coordinates. Erase the earlier residual by applying $-A_p^{-1}$ to it on the
earlier coordinates. This initial correction is finite. Upper triangularity leaves
$D_pw$ unchanged.

\subhead{From a parent to its child}
Let $t$ be the next vertex, a child of $p$. Define $h_j=-y_jR_p^j/a_j$ on $J_p$
and zero elsewhere. In local coordinates of $J_t$ put
\[
                    z_r=h_r-h_{r+1}\qquad (0\le r\le d_p+1).
\]
For $1\le j\le d_p+1$,
\[
              (U_tz)_j=\frac{a_j}{R_p^j}\sum_{r=j}^{d_p+1}z_r
                      =\frac{a_j}{R_p^j}h_j.
\]
Thus in earlier rows $U_tz$ cancels $y$ exactly and is zero off $J_p$. To cancel
the remaining error, add the vector
\[
                         c=-A_t^{-1} E_t z
\]
on indices $1,\ldots,L_t-1$. Rows at and above index $L_t$ receive nothing from
$c$. The new residual is $D_tz$ and its sum is
\[
 \sum_{v=0}^{d_p+1}(D_tz)_v
   =\sum_{r=0}^{d_p+1} z_r\sum_{k=0}^{r}a_k/R_p^k
   =\sum_{k=0}^{d_p+1}(a_k/R_p^k)h_k=-\sum_{j\in J_p} y_j=0 .
\]
The total variation of the finite string $h$ is at most $2\norm h_1$. Using $\norm
y_1\le\norm{D_p}_1\norm w_1$ and \eqref{eq:bounds}, first for $p$ and then for
$t$, gives
\[
 \norm z_1\le2\norm h_1\le\frac{\norm w_1}{4 R_p^p},
 \qquad \norm c_1\le\norm z_1 .
\]
The successive norms of the newly entered blocks are bounded by
$1,1/4,1/16,\ldots$. The increments therefore converge absolutely in $\ell^1$.
Later corrections to the first block have total norm at most
$\sum_{k\ge1}4^{-k}=1/3$, leaving norm at least $2/3$ there. For each fixed $j>0$
the residual $(Bx)_j$ is eventually zero,
and $x\mapsto (Bx)_j$ is continuous on $\ell^1$ by the row bound $a_j$. This gives
a nonzero one-sided solution after filling row zero.

\newpage
\topic{Why the negative rows converge}{backwardrows}
Since $a_n$ may grow very rapidly, summability of $x$ alone gives no control over
a row with negative index. For $s\ge0$ we need
\[
                     \sum_{n\ge1}\frac{a_{n+s}}{a_n}|x_n|<\infty .
\]
At the $k$th positive block along the branch, counting from $k=0$, the vector $w$
just entered on $J_p$ is supported at indices at most $d_p-k$. This is automatic
initially. Since $D_p$ is upper triangular, $y$ and $h$ have the same support
bound. Thus $z_r=0$ for $r>d_p-k$. As $d_t=L_t+d_p+1$, the new vector ends at
least $k+1$ positions before the end of its block.

\subhead{A cancellation at the inner boundary}
It remains to control the earlier correction $c$, which could otherwise have
entries just before the large jump at $L_t$. We claim
\[
                     c_{L_t-i}=0\qquad(1\le i\le k).
\]
For such $i$, $L_t-i>d_p-k$, so all nonzero terms in that row come from the error
part $E_t$. Using $z_r=h_r-h_{r+1}$, and $h_0=0$, gives
\[
 \begin{split}
 \frac{C_t}{a_{L_t-i}}(E_tz)_{L_t-i}
   &=\sum_r a_{r+i}R_p^{-r}(h_r-h_{r+1})\\
   &=-\sum_{j\in J_p}\frac{a_{j+i}-R_p a_{j+i-1}}{a_j}\,y_j .
 \end{split}
\]
Whenever $y_j\ne0$, the indices $j,j+i-1,j+i$ all lie in $J_p$. If $b$ is the
parent of $p$, the fraction equals $R_b^i-R_pR_b^{i-1}$ independently of $j$. The
sum vanishes by the zero sum of $y$. The upper triangular matrix $A_t^{-1}$
preserves the final $k$ zeros, proving the claim.

\subhead{Finishing the reduction}
Fix $s$ and consider a step with $k\ge s$. Since the positive vertices
are numbered in increasing order along the branch and we start counting
at $k=0$, the parent $p$ is at least $k+1$. Thus
\[
                         s\le k<p<t<L_t .
\]
In particular \eqref{eq:bounds} applies to $P_{t,s}$. Since the last $s$
entries of $c$ vanish, the cutoff in $P_{t,s}$ discards no contribution. The weighted norm
of $c$ is therefore $\norm{P_{t,s}c}_1\le\norm z_1$. The new block stays
inside $J_t$ after shifting its support by $s$. Since $R_p^s\le R_p^p$,
its weighted norm is $R_p^s\norm z_1\le\norm w_1/4$. These bounds are
summable. The finitely many earlier increments have finite support.

Set $u_n=x_n/a_n$ on $\omega$. For $s\ge1$ the contribution in absolute value from
nonnegative coordinates in row $-s$ is
\[
               a_s |u_0|+\sum_{n\ge1}\frac{a_{n+s}}{a_n}|x_n|<\infty .
\]
Thus we may successively define $u_{-s}=-\sum_{\ell\ge1}a_\ell u_{\ell-s}$. Only
finitely many negative indices occur on the right, and all have been settled.
Since $a_0=1$, this gives zero in each negative row without disturbing the others.
This proves the absolute case of the \treelm.\proofmark

\newpage
\sect{13}{Ordinary convergence and the unit circle}
We shall choose a compact set $E$ on the unit circle and a function $Q$
analytic in the disk and vanishing on $E$. Our power series will be
\[
                       P(z)=\frac{Q(z)}{1-z}.
\]
Why introduce the denominator? We shall have $a_k\to Q(1)\ne0$.
Thus for a solution of \eqref{eq:rows}, row zero gives $u_k\to0$.
Subtracting consecutive rows then gives the equations with coefficients
from $Q$. We want these equations to have a nonzero null sequence as a
solution just when $T$ has a branch.

\subhead{From paths to digits}
Write $\T=\{z\in\C:|z|=1\}$. Fix a tree $T$. Encode an entry $k$ by $k$ zeros
followed by a one. Let $X_T\subseteq 2^\omega$ consist of sequences for which
every finite initial list of completed entries belongs to $T$. A finite admissible
prefix always has the extension obtained by adding only zeros. For example, the
prefix $0011$ codes $2,0$. Infinitely many ones code a branch, and every branch
has such a code.

For $\alpha\in X_T$ and $n\ge1$ put
\[
                 p_n=3+\#\{\text{ones among the first }n\text{ bits of }\alpha\}.
\]
Form a list of radices $b_1,b_2,\ldots$ by repeating $p_n$ for $n^2$ successive
places. Write $P_0=1$ and $P_\ell=b_1\cdots b_\ell$. Use all the numbers
\[
            x=\sum_{\ell\ge1}\frac{d_\ell}{P_\ell},
            \qquad 0\le d_\ell\le b_\ell-2,\quad d_\ell\in\Z .
\]
Thus we omit the last digit at each place. With $e(t)=\exp(2\pi i t)$ let $E$
consist of all points $e((1+x)/4)$ so obtained, together with their conjugates.
This is a compact subset of the left half of the unit circle. Indeed the joint
choices of bits and digits form the paths of a finitely branching tree, and the
map to the circle is continuous. If an open cover has no finite subcover, take at
each step the first child whose cylinder still has no finite subcover. The
resulting path belongs to a member of the cover containing a whole cylinder about
it, a contradiction.

Along a branch the radices tend to infinity. Omitting one digit then
has little effect on the Fourier averages we shall use. Without a branch
each $\alpha\in X_T$ is eventually zero, so its radix eventually stays fixed.

\subhead{Covers that can be computed from finite data}
At level $n$, fix the first $n$ admissible bits and the indicated digits through
block $n$. Include the whole closed arc obtained by allowing the remaining tail of
$x$ to range from $0$ to $1/P_\ell$, where $\ell=\sum_{j\le n} j^2$. Include its
conjugate too. Each arc meets $E$ by zero continuation. Count multiplicities. With
lengths in turns, every arc has length at least $\delta_n$ and their total length
is at most $L_n$, where
\[
 \delta_n=\tfrac14(n+3)^{-n^3},\qquad
 L_n=2^n\exp\bigl(-n(n+1)/8\bigr).
\]
Indeed $\ell\le n^3$ and $b_i\le n+3$ through block $n$. For a fixed bit prefix
the fraction retained through the successive blocks is $\prod_{j\le
n}(1-1/p_j)^{j^2}$. Use $j^2/p_j\ge j/4$ and sum over at most $2^n$ prefixes,
allowing for the affine scaling and conjugation.

\newpage
\topic{A function flat on a prescribed closed set}{flat}
\phantomsection\label{flat:construction}
Write $\D$ for the open unit disk. We call an analytic function on $\D$
\emph{smooth} when all its derivatives
extend continuously to the closed disk, and \emph{flat on $K$} when all
these extensions, including the function itself, vanish on $K$. For
each closed $K\subseteq E$ we construct a smooth $Q_K$ flat on $K$ and
nonzero everywhere else on the closed disk.

Let $\mathcal I_n(K)$ consist of the covering arcs of level $n$ that
meet $K$, counted with their multiplicities. For each such arc $I$ write
$\ell_I$ for its length in turns and $\zeta_I$ for its midpoint on the circle.
On $\D$ put
\[
 H_K(z)=\sum_{n\ge1} n^4
     \sum_{I\in\mathcal I_n(K)}
       \frac{\ell_I}{1-(1-\ell_I)\overline{\zeta_I}z},
           \qquad Q_K(z)=\exp(-H_K(z)).
\]
For $K=\emptyset$ this gives $Q_K=1$. Counting multiplicities, we find that
the sum of the numerators $n^4\ell_I$ is at most
$\sum_{n\ge1}n^4L_n<\infty$. This gives local uniform convergence.
Each summand has positive real part, so $|Q_K|\le1$.

\subhead{Upper bounds on derivatives}
Suppose $K\ne\emptyset$ and put $d=\dist(z,K)>0$ for $z\in\overline\D$. For each
denominator $D_I=1-(1-\ell_I)\overline{\zeta_I}z$ we have $|D_I|\ge\ell_I$.
By the triangle inequality,
\[
 |z-\zeta_I|=|D_I-\ell_I\overline{\zeta_I}z|
             \le |D_I|+\ell_I\le2|D_I|.
\]
Since $I$ meets $K$ and each point of $I$ is within $\pi\ell_I$ of
its midpoint, $d\le |z-\zeta_I|+\pi\ell_I\le(2+\pi)|D_I|$.

Let $H^*$ be any subsum of $H_K$ and $W$ the sum of the corresponding
numerators $n^4\ell_I$. Differentiating gives
\begin{equation}\label{eq:arctail}
              |(H^*)^{(s)}(z)|\le C_s W d^{-s-1}.
\end{equation}
This includes uniform convergence of the differentiated series away from $K$.

\subhead{Decay near the zero set}
If $d\le\delta_n$, some level-$n$ arc contains a nearest point of $K$. For this
arc $|D_I|\le(2+\pi)\ell_I$ and $\re D_I\ge\ell_I$. Since $\re(1/D_I)=(\re
D_I)/|D_I|^2$ and the other terms have nonnegative real part, this single term gives
\[
            \re H_K(z)\ \ge\ n^4/(2+\pi)^2 .
\]
For $\delta_{n+1}<d\le\delta_n$ use $\log(1/\delta_{n+1})=O(n^3\log n)=o(n^4)$.
Thus $Q_K$ tends to zero faster than every power of $d$. A derivative of order $s$
is $Q_K$ times a sum of products of
derivatives of $H_K$ of total order $s$. By \eqref{eq:arctail} this costs
at most a factor $C_s d^{-2s}$ for $d\le1$. Hence for every $s,m\ge0$
there is a bound
\begin{equation}\label{eq:flat}
                  |Q_K^{(s)}(z)|\le C_{s,m}\dist(z,K)^m
\end{equation}
independent of the nonempty closed set $K$, with derivatives extended by zero on
$K$. This uniformity will allow
us to pass to decreasing intersections. The proof works for any such
covers with $\sum n^4 L_n<\infty$ and $\log(1/\delta_{n+1})=o(n^4)$.

\newpage
\topic{The coefficients and the Fourier averages}{fourier}
Here $q_k$ denotes a Taylor coefficient. Put $Q=Q_E=\sum q_k z^k$ and
$a_k=\sum_{i=0}^k q_i$. Conjugation symmetry makes the coefficients real.
To prove absolute convergence on the circle we use the following estimate.
If $g(z)=\sum g_kz^k$ is analytic in $\D$ and $g'$ extends continuously to
the closed disk, then
\begin{equation}\label{eq:taylor}
        \sum_{k\ge0}|g_k|\le |g_0|+
              \left(\sum_{k\ge1} k^{-2}\right)^{1/2}\|g'\|_\infty .
\end{equation}
Indeed, fix $0<\rho<1$. On the unit circle the series for $g'(\rho z)$
converges uniformly and the coefficient of $z^{k-1}$ is $kg_k\rho^{k-1}$.
Bessel's inequality for $1,z,\ldots,z^{m-1}$, with normalized Riemann
integration in the angular variable, gives
\[
       \sum_{k=1}^m k^2|g_k|^2\rho^{2k-2}\le \norm{g'}_\infty^2 .
\]
Let $\rho$ increase to one for fixed $m$, apply Cauchy--Schwarz with
the weights $1/k$, and then let $m\to\infty$.
For $Q$ we obtain $a_k\to Q(1)\ne0$ since $1\notin E$. In particular
$\sum a_kz^k=Q(z)/(1-z)$ has radius one.

\bd{Continuity and arithmeticity.} For $K=E$ every covering arc is used.
The contribution of level $n$ to the coefficient $h_k$ of $z^k$ in $H_E$
is the sum of its numerators times $((1-\ell_I)\overline{\zeta_I})^k$.
Its modulus is at most $n^4L_n$. The ratio of successive bounds is
$2(1+1/n)^4\exp(-(n+1)/4)<1/2$ for $n\ge16$. Each finite sum uses
only finitely many tree queries, and the midpoints are roots of unity.
The effective tail bound is independent of $T$.

Now $q_0=\exp(-h_0)$ and $Q'=-H_E'Q$ gives
$kq_k=-\sum_{j=1}^k jh_jq_{k-j}$. Thus each $a_k$ is continuous in $T$,
and from $T$ we can compute rational approximations $A_{k,s}$ with
error at most $2^{-s}$. We need no decision procedure for equality with
a rational. For rational $r$,
\[
                  r<a_k\quad\Longleftrightarrow\quad
                  (\exists s)\ r<A_{k,s}-2^{-s}.
\]
This gives a fixed arithmetic definition of each cut bit, uniformly in
$k$ and the index of $r$.

\subhead{Why the Fourier averages tend to zero}
Fix a branch. The radices along its bit sequence satisfy $b_\ell\to\infty$. For
$j\in\Z$ let $v_j$ be the limit of the uniform averages of $z^j$ over all allowed
digit prefixes of length $\ell$, using zero tails and $z=e((1+x)/4)$. Longer
uniform averages give equal weight to each prefix of length $\ell$.
The phase error from any further continuation is at most $2\pi|j|/(4P_\ell)$.

For $N=|j|/4$ large take $\ell$ least with $P_\ell\ge2N$. For every prefix length
$L\ge\ell$ the average factors into digit averages, up to a phase.
At position $i$ let $A$ be the allowed average and $w$ the omitted
term. The full average is $A+(w-A)/b_i$, so the change is at most
$2/b_i$. Replace the factors at positions $\ell-1,\ell$ by full
averages, at total cost at most
$2/b_{\ell-1}+2/b_\ell$. The two full digits combine to give each integer
$r=d_{\ell-1}b_\ell+d_\ell$ in the indicated range once. The pair has modulus
\[
 \left|\frac1{b_{\ell-1}b_\ell}\sum_{r=0}^{b_{\ell-1}b_\ell-1} e(rN/P_\ell)\right|
      \le\frac{P_{\ell-2}}{2N}<\frac1{b_{\ell-1}},
\]
by the geometric sum and $\sin(\pi t)\ge2t$ for $0\le t\le1/2$. All other factors
have modulus at most one. For fixed $j$ the estimate holds for every $L\ge \ell$.
Passing to the limit
in $L$ gives $|v_j|\le3/b_{\ell-1}+2/b_\ell$, which tends to zero as $|j|\to\infty$.

\newpage
\topic{Two finite identities}{shifts}
We now pass from $Q$ to $P$ and back. Put
$A_n(j;w)=\sum_{k=0}^n a_kw_{j+k}$, and let $(Sw)_j=w_{j+1}$.
Since $a_0=q_0$ and $a_k-a_{k-1}=q_k$ for $k\ge1$, we have
\begin{align}
 A_n(j;v-Sv)&=\sum_{k=0}^n q_kv_{j+k}-a_nv_{j+n+1},\label{eq:forward}\\
 A_n(j;u)-A_{n-1}(j+1;u)&=\sum_{k=0}^n q_ku_{j+k}\qquad(n\ge1).
 \label{eq:return}
\end{align}
In \eqref{eq:forward} we difference the sequence. In \eqref{eq:return}
we difference two rows, stopping at the same last coordinate.

\bd{A branch gives a bilateral solution.} For the averages just constructed,
every sample point $z$ belongs to $E$. Average the identity $z^jQ(z)=0$.
The tail after degree $n$ has modulus at most $\sum_{k>n}|q_k|$,
independently of the length of the digit prefix. We may therefore pass
to the limit to obtain
\[
                      \sum_{k\ge0}q_kv_{j+k}=0\qquad(j\in\Z).
\]
Since $a_n$ is bounded and $v_{j+n+1}\to0$, \eqref{eq:forward} gives
a real bilateral solution $u_j=\re(v_j-v_{j+1})$ of \eqref{eq:rows}.
It is nonzero. Indeed $v_0=1$ and $\re v_1\le0$, since $E$ lies in
the left half-plane.

\subhead{What every one-sided solution must satisfy}
Let $u$ now be any one-sided solution of \eqref{eq:rows} with ordinary
convergence. Since $a_k$ tends to a nonzero limit, the terms in row zero
give $u_k\to0$. By \eqref{eq:return},
\[
                    \sum_{k\ge0}q_k u_{j+k}=0\qquad(j\ge0).
\]
Only finite sums were rearranged. We can write this last system as
$Q(S)u=0$.

For $g(z)=\sum g_kz^k$ with $\norm g_1=\sum |g_k|<\infty$, define
$g(S)=\sum g_k S^k$ on complex $c_0$. The series converges in operator
norm since $\norm{S^k}\le1$. Multiplying absolutely convergent series
gives $(gh)(S)=g(S)h(S)$. Thus
\[
                   J=\{g:\norm g_1<\infty,\ g(S)u=0\}
\]
is an ideal, closed in the coefficient norm $\norm{\cdot}_1$ since
$\norm{g(S)}\le\norm g_1$. We know that $Q_E\in J$. To prove $u=0$
it suffices to prove $1\in J$.

This is where the zero set of $Q_E$ enters the argument a second time.
If $Q_E$ had no zeros on the closed disk, its reciprocal would be smooth,
hence would have summable coefficients by \eqref{eq:taylor}, and we
could simply multiply by it. We shall instead show how to remove part
of the zero set while staying in $J$.

\newpage
\topic{Passing to smaller zero sets}{admissible}
Call a closed set $K\subseteq E$ \emph{admissible} if $Q_K\in J$. Thus
$E$ is admissible. Since $Q_\emptyset=1$, our goal is to prove that
$\emptyset$ is admissible when $T$ has no branch. We shall need two properties of
admissible sets. Admissibility passes to larger closed subsets of $E$,
and it passes to intersections of decreasing sequences. The first
property will explain why we need try each deletion only once.

\bd{Flat functions.} If $K$ is admissible, every smooth analytic function
$g$ flat on $K$ belongs to $J$.

\bd{Proof.} The assertion is immediate if $K=\emptyset$. Otherwise split
$H_K=F_r+G_r$ at level $r$, taking for $F_r$ the finite sum below that
level. Since $\exp(F_r)$ is analytic on a neighborhood of the closed disk,
its Taylor coefficients are absolutely summable. The same holds for $g$
by \eqref{eq:taylor}. Since $Q_K\in J$ and $J$ is an ideal,
\[
                  g\exp(-G_r)=g\exp(F_r)Q_K\in J.
\]
We show that these functions converge to $g$ in the coefficient norm.
Put $W_r=\sum_{n\ge r}n^4L_n$ and $d=\dist(z,K)$. For $d>0$,
\eqref{eq:arctail} and $\re G_r\ge0$ give
\[
 |1-\exp(-G_r)|\le |G_r|\le C W_r/d,\qquad
 |(\exp(-G_r))'|\le C W_r/d^2 .
\]
Taylor's formula on the segment from a nearest point of $K$ gives
$|g|\le C_g d^2$ and $|g'|\le C_g d$. Thus $g(1-\exp(-G_r))$ has modulus
at most $C'W_r d$ and its derivative has modulus at most $C'W_r$.
To see why the bounds extend to $K$, write the difference as
\[
             g-g\exp(F_r)Q_K .
\]
In this form it is smooth on the closed disk. Both bounds therefore
extend by continuity. Since $W_r\to0$, the difference and its first
derivative tend uniformly to zero on the closed disk.
Apply \eqref{eq:taylor} to the differences and use closedness of $J$.\proofmark

\bd{Upward closure.} If $K$ is admissible and $K\subseteq L\subseteq E$
with $L$ closed, then $L$ is admissible. Indeed $Q_L$ is flat on $K$.

\subhead{Decreasing intersections}
Let $K_0\supseteq K_1\supseteq\cdots$ be admissible and put
$K=\bigcap_n K_n$. We claim that $K$ is admissible. We may suppose
all $K_n$ nonempty. Then $K\ne\emptyset$ by compactness.

Near $K$, \eqref{eq:flat} makes $Q_{K_n}$ and $Q_{K_n}'$ uniformly small
for all $n$, since $\dist(z,K_n)\le\dist(z,K)$. The same holds for $K$.
Where $\dist(z,K)\ge\eta>0$, we eventually have
$\dist(z,K_n)\ge\eta/2$ uniformly. Indeed, by compactness all sufficiently
late $K_n$ lie in the $\eta/2$ neighborhood of $K$.

A closed covering arc disjoint from $K$ eventually misses $K_n$,
again by compactness. An arc meeting $K$ meets every $K_n$.
Thus finitely many levels eventually agree exactly. On the region away
from $K$, \eqref{eq:arctail} bounds the remaining tails of $H$ and $H'$
uniformly. We obtain uniform convergence of the functions $Q_{K_n}$
and their first derivatives to $Q_K$ and $Q_K'$ on the whole disk.
By \eqref{eq:taylor} and closedness of $J$, $Q_K\in J$.\proofmark

\newpage
\topic{A well-founded tree forces the zero solution}{remove}
Suppose $T$ has no branch. We shall show that from any nonempty
admissible set we can remove a relatively open piece and still have an
admissible set.

For $p\ge3$ let $C_p$ consist of the points $e(x)$ where $x$ has an
expansion in base $p$ with digits $0,\ldots,p-2$, and their conjugates.
The set $C_p$ is compact and $z\in C_p$ implies $z^p\in C_p$.
There is a smooth $\phi_p$ flat on $C_p$ with $\phi_p(0)\ne0$. In
the \hyperref[flat:construction]{construction of the flat functions}
use the two conjugate families of arcs after $n^2$ digits. Each length
is $p^{-n^2}$ and their sum is at most $2(1-1/p)^{n^2}$, as required.

Each $\alpha\in X_T$ is eventually zero, so its radices eventually equal
some $p$. Cut off the first $\ell$ digits before such a tail. For $z=e((1+x)/4)$
raising to the power $m=4P_\ell$ gives $e(P_\ell x)$, removing the prefix.
The same holds with conjugates. Hence the closed sets
\[
 F_{m,p}=\{z\in\T:z^{mp^j}\in C_p\text{ for all }j\ge0\}
                 \qquad(m\ge1,\ p\ge3)
\]
cover $E$.

\bd{Removing one arc.} Let $K$ be nonempty and admissible. By the nested
balls argument of \S\ref{sec:4}, some $F_{m,p}$ contains a nonempty
relatively open part of $K$. Take a basic open arc $U$ with
$\emptyset\ne U\cap K\subseteq F_{m,p}$ and put $K'=K\setminus U$.
For each $j\ge0$ the product $Q_{K'}(z)\phi_p(z^{mp^j})$ is flat on $K$.
The first factor is flat on $K'$ and the second on $U\cap K$. Thus
the product belongs to $J$. Writing $\phi_p(z)=\sum c_\ell z^\ell$, we have
\[
 \norm{(\phi_p(S^{mp^j})-\phi_p(0)I)u}_\infty
     \le \sum_{\ell\ge1}|c_\ell|\,\sup_{r\ge mp^j}|u_r|\longrightarrow0 .
\]
Apply $Q_{K'}(S)$ and use $\phi_p(0)\ne0$. We obtain $Q_{K'}(S)u=0$,
so $K'$ is admissible.

\bd{One pass through the base.} Enumerate a base of open arcs as
$(U_n)_{n\ge0}$. Put $K_0=E$. Given $K_n$, put $K_{n+1}=K_n\setminus U_n$
if this remainder is admissible, and $K_{n+1}=K_n$ otherwise.
This is a recursion on $\omega$ in ZF. Induction gives admissibility
at every step. By the intersection property $K_*=\bigcap_n K_n$ is admissible.

If $K_*\ne\emptyset$, some $U_n$ meets $K_*$ and $K_*\setminus U_n$ is
admissible. But
\[
                     K_*\setminus U_n\subseteq K_n\setminus U_n .
\]
Upward closure shows that $K_n\setminus U_n$ was already admissible at step $n$.
We would have removed $U_n$ then, a contradiction. Thus $K_*=\emptyset$,
so $1\in J$ and $u=0$.\proofmark

\subhead{No nonzero absolute scalar solution}
This time $T$ may have a branch. For a one-sided absolute scalar solution,
row zero gives $u\in\ell^1(\omega)$ since $a_k$ has a nonzero limit.
Form $J$ for this $u$ and split $H_E=F_r+G_r$ as before. Since
$\exp(F_r)$ has absolutely summable coefficients and $Q_E\in J$, the ideal $J$
contains $\exp(-G_r)=\exp(F_r)Q_E$ for every $r$.
These functions are bounded by one in the disk and tend to $1$ locally
uniformly. By Cauchy's formula their Taylor coefficients are bounded
by one and converge coefficientwise to those of $1$.

In row $j$ we can pass to the limit against the summable tail
$(u_{j+k})_{k\ge0}$. This gives $u_j=0$. For a bilateral solution apply
the same argument to each shifted forward tail. We need no summability
on the negative half-line. This proves the ordinary case of the \treelm{} and
completes \theoreme.\proofmark

\newpage
\sect{14}{The same arithmetic and different solvability}
In the example of \S\ref{sec:6} the two models agree on the endpoints
$n,m$ of a gap but disagree on whether $m=n+n$. What happens if they
have the same addition and multiplication? They then agree on every
arithmetic test with common number parameters. For a common coefficient-sequence
code they construct the same tree of finite approximations to a
scalar witness, with nodes coded by numbers.

The existence of a branch is another matter. To see this, we now use
the arithmetic reductions from trees to coefficients. We argue externally
in ZFC.

\phantomsection\label{thm:F}
\key{\bd{Theorem F (Nonabsoluteness with the same arithmetic).} Assume
$\operatorname{Con}(\mathrm{ZF})$. There are countable, isomorphic,
$\omega$-nonstandard models $M,N$ of ZF on the same domain, with the
same ordinals in the same order and the very same structure
$(\omega,0,1,+,\cdot,{<})$. They share two coefficient-sequence codes with the
following properties.
\par\smallskip
\bd{Ordinary convergence.} For a series of radius one, $M$ has no
solution and $N$ has a bijective solution. Neither model has a solution
with absolute convergence for this series.
\par\smallskip
\bd{Absolute convergence.} For a series of radius zero with positive
integer coefficients, $M$ has no absolutely convergent solution and
$N$ has a bijective absolutely convergent solution.}

Here each code is the same domain element in both models, with the
same members at \emph{every} internal natural number. For each code
a fixed standard arithmetic formula defines its bits in both models
from one and the same nonstandard number $i_-$. Each model interprets
the resulting sequence on its own real line.

\subhead{How can isomorphic models disagree?}
For a fixed standard formula $\varphi(i)$ of set theory, an isomorphism
$\pi\colon M\to N$ gives
\[
          M\models\varphi(i)\quad\Longleftrightarrow\quad
                       N\models\varphi(\pi(i)).
\]
To obtain a disagreement at $i$ itself we must therefore move $i$.
The same reasoning applies to a coefficient-sequence code. For each of
the two codes in \theoremf{} the models disagree on the corresponding
existence assertion. Thus no isomorphism from $M$ onto $N$ fixes either code.

We shall find two numbers $i_+,i_-$ in one model $M$ and an
automorphism of its arithmetic carrying $i_+$ to $i_-$. The model
will have a branch through $T_{i_+}$ and none through $T_{i_-}$,
where $(T_i)$ is a fixed recursive family. Relabeling the universe
will give an isomorphism from $M$ to $N$ which takes the first index
to the second. Our comparison, however, uses $i_-$ in \emph{both} models.

The proof has two parts. We first arrange that the two numbers have the
same arithmetic type but differ on membership in the model's set of true
arithmetic sentences. We then express membership in this set by the
existence of a branch.

\newpage
\topic{An arithmetic automorphism that moves truth}{truth}
\bd{Proof of Theorem F.} Let $\mathcal A^M$ denote the arithmetic structure of a
model $M$ of ZF. Inside $M$ the satisfaction relation for this \emph{set}
structure exists. Let $D^M\subseteq\omega^M$ be the external collection of numbers
the model regards as codes of true arithmetic sentences. Nonsentence codes are
excluded.

\subhead{Two numbers of the same arithmetic type}
No standard parameter-free arithmetic formula defines $D^M$ in $\mathcal A^M$.
Indeed, given a proposed formula $\theta(v)$, the diagonal lemma gives a standard
sentence $\lambda$ with
\[
          \mathrm{PA}\vdash\lambda\longleftrightarrow
                  \neg\theta(\ulcorner\lambda\urcorner).
\]
For this standard sentence, internal satisfaction agrees with truth in the
external structure $\mathcal A^M$, by the finite induction on its syntax. We
obtain a contradiction. This argument makes no external truth claim about
nonstandard formulas.

By consistency and completeness, start with a countable model of ZF.
We use the idea of Svenonius's definability theorem
\cite[Corollary~19.2]{Henson}, keeping the full set-theoretic structure
throughout the elementary extensions.

Given any finite list of standard parameter-free unary arithmetic formulas, some
cell of their truth-value partition meets both $D$ and its complement. Otherwise a
finite disjunction of cells would define $D$. Compactness with the elementary
diagram now gives a countable elementary extension with two numbers $i_+,i_-$ such
that
\[
              i_+\in D,\qquad i_-\notin D,\qquad
              \operatorname{tp}_{\rm ar}(i_+)=\operatorname{tp}_{\rm ar}(i_-).
\]
Here $D$ is specified in the set-theory language by its fixed definition. The
types use only the language of arithmetic, without parameters.

\subhead{Extending the map in both directions}
Begin with $i_+\mapsto i_-$. Given a finite partial elementary map $\bar
a\mapsto\bar b$ of the arithmetic reduct, take a number $c$ to add on the left.
Ask for $d$ realizing over $\bar b$ the arithmetic type of $c$ over $\bar a$.
Every finite part is realized already, by partial elementarity applied to the
existential closure of that part in the new variable.

Use compactness with the elementary diagram of the \emph{full set-theoretic model}
to realize the type in a countable elementary extension. The old partial map
remains elementary on the arithmetic reduct. Do the same in reverse to include
prescribed numbers in the range.

At each stage enumerate the natural numbers of that countable model. At stage $s$,
by finitely many such steps, include in both domain and range the first $s$
numbers from each enumeration through stage $s$. Start the next stage with the
extension obtained. In the elementary union $M$ the union map $\sigma$ is an
automorphism of $\mathcal A^M$ sending $i_+$ to $i_-$. Still $i_+\in D^M$ and
$i_-\notin D^M$. Both numbers are nonstandard, since the automorphism moves $i_+$
to a different number and fixes every standard numeral.

Thus $\sigma$ cannot extend to an automorphism of the set-theoretic
model $M$. We shall extend it to a permutation of its domain and use
that permutation to define the membership relation of $N$.

\newpage
\topic{One tree and two coefficient-sequence codes}{commoncodes}
\bd{A uniform tree.} There is a fixed recursive family of trees $T_i$ on $\omega$
such that ZF proves, for every natural number $i$,
\[
               T_i\text{ has a branch}\quad\Longleftrightarrow\quad i\in D .
\]
To see this, ask for a set of numbers coding the truth values of arithmetic
formulas with finite assignments. Require the compositional clauses for atomic
formulas, Boolean operations and quantifiers, and require that $i$ code a sentence
assigned true. These are arithmetic conditions on one real. ZF constructs the
satisfaction relation by recursion and proves its uniqueness internally.

Put this \emph{fixed test} in prenex form, supply least witnesses for
its existential number quantifiers, and combine these functions and
the truth bits in one sequence. Bounded simulation as in \S\ref{sec:6}
gives $T_i$. The equivalence is a single theorem of ZF for all $i$.
We have made no external induction on the sentence coded by $i$.

\subhead{Relabeling the universe}
For each $i$ take the two cut codes supplied by the \treelm{} for $T_i$.
Also code the tree itself by numbers. Mark all odd positions, encode
membership of node number $k$ at position $2k+2$, and leave zero absent.
We use this subset of $\omega$ to compare trees. We need no identification
of the models' internal sets of ordered pairs.

For each of the three coding operations $c$, a fixed standard arithmetic
formula with parameter $i$ defines $k\in c_i$. Thus
\[
             k\in^M c_{i_+}^M
           \quad\Longleftrightarrow\quad \sigma(k)\in^M c_{i_-}^M.
\]
Extend $\sigma$ to a permutation $\pi$ of the domain of $M$ fixing all
ordinals at and above $\omega^M$ and taking each $c_{i_+}^M$ to
$c_{i_-}^M$. Indeed, the codes are proper unbounded subsets of the internal
$\omega$, hence nonordinals. For cut codes this follows already by varying
the rational at coefficient index zero. The equivalence above preserves
all equalities and inequalities among the three codes. Thus the prescribed
map on codes is a bijection from a finite set $A$ onto a finite set $B$.
Even if $A$ and $B$ overlap, we can extend it to a permutation of the
nonordinals. Map $B\setminus A$ bijectively onto $A\setminus B$ and
fix all nonordinals outside $A\cup B$.

Transport membership as in \S\ref{sec:6} by setting
$\pi(x)\in^N\pi(y)$ iff $x\in^M y$. On the ordinals $\pi$ is an order
automorphism and on the natural numbers it is an arithmetic automorphism.
Thus the ordinal orders of $M$ and $N$ coincide literally, as do their arithmetic
reducts. For each coding operation,
$c_{i_-}^N=\pi(c_{i_+}^M)=c_{i_-}^M$, and for every common $k$,
\[
 k\in^N c_{i_-}^M\ \Longleftrightarrow\
 \sigma^{-1}(k)\in^M c_{i_+}^M\ \Longleftrightarrow\ k\in^M c_{i_-}^M .
\]
At $i_-$ the tree has a branch in $N$ and none in $M$. Apply
\eqref{eq:tree} in each model, once for each mode, to obtain the stated
comparisons.\proofmark

Why do the rank arguments of \S\ref{sec:6} fail? Following the
branch of $N$ for the standard finite lengths and reading off the ranks
in $M$ gives an external descending sequence of common ordinals. That order is
ill-founded. To argue
inside $N$ we would need a function which $N$ recognizes as a decreasing
rank on the tree. No such function exists in $N$, since $N$ has a branch.
The two models agree on the ordering of the possible rank values. This
does not give them the same rank functions.

\newpage
\pdfbookmark[1]{Appendix. Two scalar arguments}{appendix}
\subhead{Appendix. Two scalar arguments}
\pdfbookmark[2]{Bilateral interpolation from P\'olya's theorem}{polyaapp}
\phantomsection\label{app:polya}
\subhead{Bilateral interpolation from P\'olya's theorem}
In \S\ref{sec:7} we solved the nonnegative rows by successive corrections
and then the negative rows by substitution. We can also treat the two
sets of rows together, using the following criterion.

\bd{Solvability theorem (P\'olya, 1938).}
Let $(d_{ij})_{i,j\geq0}$ be an infinite matrix. Suppose that for every
row $i$ and every $\delta>0$ there are infinitely many columns $j$ with
\[
     d_{ij}\ne0,\qquad \sum_{r<i}|d_{rj}|<\delta |d_{ij}|.
\]
Then for every right side $(b_i)$ the system
$\sum_{j\geq0}d_{ij}v_j=b_i$ has a solution with absolute convergence
in every row. See \cite[Satz~I, condition~B$'$, pp.~234--235, 251--252]{Polya},
\cite[Theorem~1]{Copping} and \cite[\S 2.2]{Malafosse}.

For each nonzero entry $d_{ij}$ divide the sum of the absolute values
of the entries above it by $|d_{ij}|$. In each row we need infinitely
many of these ratios below any given $\delta>0$. In \S\ref{sec:7}
we used just such a column to correct row $n$. How can we arrange this
for the negative rows as well?

\pdfbookmark[2]{Repeating the negative columns}{negative}
\bd{Repeating the negative columns.}
The empty prescription is met by $u=0$. Otherwise, as in \S\ref{sec:7},
we may assume $a_0\ne0$. Translate the prescribed indices into $[0,b]$,
fill gaps with zeros and move the fixed terms to the right side.
Put $a_t=0$ for $t<0$. The remaining unknowns have indices $m<0$ or
$m>b$, and the entry in row $i$, column $m$ is $a_{m-i}$. Order the rows as
\[
                   0,-1,1,-2,2,\ldots .
\]
In row $-n$ with $n>0$, column $-n$ has entry $a_0$ and vanishes in
every preceding row. Repeat column $-n$ countably often, giving each
copy its own unknown. This supplies infinitely many columns with ratio
zero in row $-n$, so the criterion holds in that row. Absolute convergence
will allow us to combine the copies again.

\bd{Checking the remaining rows.} Enumerate each column $m>b$ once,
together with all copies of the negative columns. Row zero has infinitely
many nonzero entries by \eqref{eq:small}. For $n>0$, the rows preceding
row $n$ have indices $-n,\ldots,n-1$.
In column $p+n$ the ratio of the sum of the absolute values of these
earlier entries to the absolute value of the current entry is
\[
    \frac{\sum_{i=-n}^{n-1}|a_{p+n-i}|}{|a_p|}
      =\sum_{s=1}^{2n}\frac{|a_{p+s}|}{|a_p|}.
\]
By \eqref{eq:small} this is less than $2n\epsilon$ for arbitrarily large $p$.
Take $\epsilon=\delta/(2n)$. P\'olya's theorem gives a solution with
absolute convergence in every row.

\bd{Combining the copies.} For $m<0$, the unknowns on copies of column $m$ are absolutely summable
by row $m$, since their coefficient there is $a_0\ne0$. Set $u_m$ equal to
their sum. Regrouping is valid in every row. Take real parts if necessary
and undo the translation.\proofmark

\newpage
\pdfbookmark[2]{A tail bound for Combes's theorem}{combesbound}
\phantomsection\label{app:combes}
\subhead{A tail bound for Combes's theorem}
To justify the applications to ordinary convergence in
\S\S\ref{sec:8}--\ref{sec:9} directly in ZF, we give a finite elimination
argument. When $a_n=1$ for all $n$, we subtracted row one from row zero in
\S\ref{sec:8}.
For more general coefficients we shall subtract suitable multiples
of rows $1,\ldots,M$ so as to cancel $u_1,\ldots,u_M$. The question is
whether we can control what is left.

\key{\bd{Tail estimate.} Under the hypotheses of Combes's theorem in
\S\ref{sec:2}, for $u\in\V_\omega$ and $M\geq1$ we have
\[
     |u_0|\leq \sup_{q\geq p>M}\left|\sum_{n=p}^{q}a_nu_n\right|.
\]
}

\bd{Proof.} Since $a_0=1$, cancellation determines the multipliers
$c_1,c_2,\ldots$ successively. To cancel $u_n$ at step $n$ we require
\[
             a_n=\sum_{j=1}^n c_j a_{n-j}\qquad(n\geq1).
\]
The inequalities $c_n\geq0$ are Kaluza's sign conclusion
\cite{Kaluza1928}. See \cite[Theorem~1.3]{Kaluza} for positive radius and
\cite[Lemma~8]{Toth} for formal series. Indeed, $c_1=a_1$, and for $n\geq2$ the induction hypothesis gives
\[
    \sum_{j=1}^{n-1}c_j a_{n-j}
       \leq\frac{a_n}{a_{n-1}}\sum_{j=1}^{n-1}c_j a_{n-1-j}=a_n.
\]
Thus $c_n\geq0$ for all $n\geq1$.

For $u\in\V_\omega$ and a fixed $M\geq1$, subtract $c_j$ times row $j$ from row zero for
$1\leq j\leq M$. Truncate at a common coordinate $u_N$, $N>M$.
The coefficients of $u_1,\ldots,u_M$ cancel. Letting $N\to\infty$ with
$M$ fixed gives
\[
      0=u_0+\sum_{n>M}w_n a_n u_n,\qquad
      w_n=1-\sum_{j=1}^M c_j\frac{a_{n-j}}{a_n}.
\]
The full convolution and $c_j\geq0$ give $0\leq w_n\leq1$. For fixed $j$ the ratio
\[
     \frac{a_{n-j}}{a_n}
       =\prod_{k=0}^{j-1}\frac{a_{n-k-1}}{a_{n-k}}
\]
is nonincreasing in $n$ by the hypothesis on successive ratios.
Thus $w_n$ is nondecreasing.
For $t_n=a_nu_n$, summation by parts gives
\[
     \sum_{n=M+1}^N w_n t_n
       =w_{M+1}\sum_{n=M+1}^N t_n+
         \sum_{p=M+2}^N(w_p-w_{p-1})\sum_{n=p}^N t_n .
\]
The nonnegative multipliers sum to $w_N\leq1$. Letting $N\to\infty$ yields
\[
       |u_0|\leq\sup_{q\geq p>M}\left|\sum_{n=p}^q a_nu_n\right|.
\]
The right side tends to zero by the Cauchy criterion for row zero. Thus
$u_0=0$. Apply the same argument to each forward shift.\proofmark

\newpage
\pdfbookmark[1]{References}{references}
\begingroup
\renewcommand{\refname}{\sffamily\large\color{ink}References}

\endgroup
\end{document}